\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,shapes.geometric}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    bookmarksnumbered=true,
    pdflang=en,
    pdftitle={Arithmetic easiness VI: p-adic moments and free convolution},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem{introtheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Arithmetic easiness\\VI: p-adic moments and free convolution}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}

\maketitle

\begin{abstract}
We study the Bell and Catalan moments arising from $S_N$ and $S_N^+$ over $\mathbb C_p$. We determine when the Poisson law has a bounded realization on a compact set and study $P\mu=tT_*\mu$ at the critical valuation. We compute the logarithmic growth filtration for $P=x^m$. A functional of finite order on a compact set has a D-finite moment series precisely when it is a finite sum of evaluations of derivatives. We apply this criterion to free sums and products.
\end{abstract}

\begin{figure}[!b]
\footnotesize
\raggedright
\rule{.28\textwidth}{.4pt}\par
\vspace{2pt}
\end{figure}

\begingroup
\color{linkred}
\hypersetup{linkcolor=linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\setlength{\parskip}{1.4pt plus 2pt minus .4pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

How many fixed points does a uniform random permutation have? This number is the main character $\chi=\sum_i u_{ii}$ of $S_N$. Its $k$th moment counts orbits on words of length $k$, hence partitions with at most $N$ blocks. With $h$ denoting Haar integration, we have~\cite{banica,bsp}
$$
\begin{aligned}
S_N&:\quad h(\chi^k)=\#P(k)=B_k &&(N\ge k)\\
S_N^+&:\quad h(\chi^k)=\#NC(k)=C_k &&(N\ge4)
\end{aligned}
$$
Thus all partitions give the Bell numbers, and noncrossing partitions give the Catalan numbers.

Over the reals these are the moments of the Poisson law $p_1$ and the free Poisson law $\pi_1$, respectively. What happens over $\mathbb C_p$?

For fixed $N$ the law $\mu_N$ of $\chi$ on $S_N$ is a finite sum of point masses on $\mathbf Z_p$. Only the identity has $N$ fixed points, so
$$\mu_N(\{N\})=\frac{1}{N!},\qquad \|\mu_N\|\ge p^{v_p(N!)}\longrightarrow\infty$$
The moments stabilize one by one, but the norms are unbounded. Can the limiting moments come from a bounded measure if we allow any compact subset of $\mathbb C_p$? What happens to sums and products of free variables? Both questions arise in~\cite{OB}.

Take the Bell numbers. By the congruences of Barsky \cite{Barsky} they are periodic modulo each power of $p$. The polynomial $X^p-X-1$ governing the first congruence splits over $\mathbb F_{p^p}$. Can we realize them by a bounded measure on the integers of the unramified extension of degree $p$? In fact the translation equation for the Poisson law determines where to look for the support.

Throughout, $C=\mathbb C_p$, $|p|=p^{-1}$, $v=v_p$ and $v(0)=+\infty$. A bounded measure on a compact $E\subset C$ is a continuous $C$-linear functional on $C(E,C)$ with its supremum norm. We identify measures on different compact sets by extending them by zero to their union. Put $T(x)=x+1$ and let $T_*$ denote pushforward. The moments of the Poisson law $p_t$ are the Touchard polynomials
$$B_n(t)=\sum_{k=0}^n S(n,k)t^k$$
where $S(n,k)$ are the Stirling numbers of the second kind.

{\samepage
\begin{introtheorem}
The law $p_t$ has a bounded realization on a compact set exactly when
$$v(t)\ge\frac{1}{p-1}$$
The measure is then unique, supported on $\mathbf Z_p$ and of norm $1$. In particular, the Bell numbers $B_n(1)$ have no such realization, even after any finite extension of $\mathbb Q_p$.
\end{introtheorem}
\par}

The threshold on $\mathbf Z_p$ was obtained in \cite{OB}. The new point is that the translation identity forces the support to descend to $\mathbf Z_p$. Even allowing derivatives of any fixed finite order leaves the threshold unchanged.

For a nonconstant polynomial $P\in C[x]$ write $Z(P)$ for its zero set. For a root $a$ of multiplicity $m_a$ whose coset $a+\mathbf Z_p$ contains no other root, define
$$Q_a(s)=\frac{P(a+s)}{s^{m_a}},\qquad b_a=\int_{\mathbf Z_p}v(Q_a(s))\,ds$$
where $ds$ is real Haar probability. The integrand is locally constant, so this is a finite average of rational numbers.

{\samepage
\begin{introtheorem}
Fix $t\in C^\times$. Every compactly supported bounded solution of
$$P\mu=tT_*\mu$$
is supported on $Z(P)+\mathbf Z_p$. For pairwise disjoint root cosets the dimension is
$$\#\{a\in Z(P)\mid v(t)\ge b_a+\frac{m_a}{p-1}\}$$
Each qualifying coset contributes one explicit independent solution.
\end{introtheorem}
\par}

For $P(x)=x^m$ a norm estimate on finite cycles forces support on $\mathbf Z_p$. At the critical valuation the series of atoms need not converge in norm.

There is a differential equation behind this question. Put $u=1+z$ and $\theta=u\,d/du$. On $\mathbf Z_p$ the Amice transform gives
$$y(u)=\int_{\mathbf Z_p}u^x\,d\mu(x),\qquad P(\theta)y=tuy$$
We are counting the bounded solutions on $|u-1|<1$. How fast can the others grow? For a monic polynomial of degree $d$ with roots in $\mathbf Z_p$ and $v(t)\ge d/(p-1)$, every formal solution at $1$ converges throughout this disc. Its coefficient of $z^n$ is $O((n+1)^{d-1})$ in absolute value. For $P=x^m$ we get the exact logarithmic growth filtration. The space with coefficient bound $O((n+1)^\alpha)$ has dimension $\min(m,1+[\alpha])$ for $\alpha\ge0$.

For the bounded solution with $P=x^m$ we normalize finite sums of atoms. For a general $P$ a continuous change of weight reduces each separated root to this example. We also treat integer translates in a common coset, certain sublinear approximation conditions above the threshold and equally spaced classes $b+j/m$ modulo $\mathbb Z$ at the boundary, with $0\le j<m$, $p\nmid m$ and equal multiplicities.

What if $2$ roots lie in the same coset? For $P=x(x-a)$ with $a\in\mathbf Z_p$, the first $2$ moments determine the others by recursion. Changing $x$ to $y=x-a$ gives $y(y+a)$ and commutes with translation, so the gaps $a$ and $-a$ give the same dimension. At $p=5$ and $v(t)=1/2$ we get dimension $2$ for the gap $1/3$, but only $1$ for $1/4$. The explanation lies in their digits.

{\samepage
\begin{introtheorem}
Take $a=\sum_{i\ge0}c_i p^i\in\mathbf Z_p-\mathbb Z$ with $0\le c_i<p$. At $v(t)=2/(p-1)$ the bounded measures solving $x(x-a)\mu=tT_*\mu$ on $\mathbf Z_p$ form a space of dimension $2$ exactly when the sums
$$S_n=\sum_{i=0}^{n-1}\big(2c_i-(p-1)\big)$$
eventually stay in some interval of length $2$. There are also gaps $a$ for which the dimension is $1$ for every $t\ne0$ with $v(t)\ge2/(p-1)$.
\end{introtheorem}
\par}

For a monic polynomial of degree $d$ with all roots in $\mathbf Z_p$ we give a test for the dimension using minors. To attain dimension $d$ the roots must be distinct modulo $\mathbb Z$. The remaining condition is boundedness of the weights obtained by successive translation from each root. At the critical valuation $d/(p-1)$ we decide this by a finite graph whenever the differences are rational. The main difficulty is necessity, since a measure need not be a convergent sum of atoms. We vary the parameter by multiplying by the binomial series $(1+z)^x$, then isolate one weight at a time by a finite interpolation.

At $p=3$ the same polynomial $P(x)=x(x+1/13)$ gives dimension $1$ at $t=3$ and dimension $0$ at $t=-3$. The valuations agree, but contributions from different paths can cancel in a product of transition matrices. Keeping the leading units gives the dimension as a limiting rank. For rational root differences at the critical valuation we obtain the stable rank of one finite matrix. This works with any number of integer orbits and any multiplicities.

A separate issue concerns differential equations for moment series. For bounded measures on $\mathbf Z_p$, the dilation problem raised in~\cite{OB} was settled in~\cite{GL}. We consider the larger class of finite-order functionals on compact subsets of $C$ in the sense of divided differences. Thus we bound the functional on polynomials by the suprema of their divided differences through order $h$, including repeated nodes. This convention retains derivatives at isolated points. We call a series D-finite if it solves a nontrivial homogeneous linear differential equation with polynomial coefficients.

{\samepage
\begin{introtheorem}\label{p:thmc}
Let $\Lambda$ have order at most $h$ on a nonempty compact $E\subset C$, with $h\ge 0$ an integer. Its ordinary moment series is D-finite exactly when $\Lambda$ is a finite linear combination of evaluations of derivatives of orders $0,\ldots,h$ at points of $E$. In that case its Cauchy transform is rational, with poles of order at most $h+1$. All poles lie among the zeros of the leading coefficient of any nontrivial homogeneous differential equation with polynomial coefficients annihilating the Cauchy transform.
\end{introtheorem}
\par}

For $h>0$ the pole bound is attained by evaluation of the $h$th derivative at one point. In several variables we bound the poles of all coefficient slices simultaneously. In particular a bounded measure on a compact subset of $C^r$ with D-finite joint moment series has finite support. This gives concrete tests for Raney laws and factorial ratios, even on arithmetic progressions. In several variables a product of factorials of integral linear forms with coefficients $\ge0$ is excluded as soon as a nontrivial factorial remains after combining equal forms and extracting fixed shifts.

Can we realize bounded measures as the laws of free variables? A law is a linear form $\mu:C[x]\to C$ with $\mu(1)=1$ and moments $m_n=\mu(x^n)$. For free variables of laws $\mu,\nu$ we write $\mu\boxplus\nu$ and $\mu\boxtimes\nu$ for the laws of their sum and product. A point mass $\delta_a$ has moments $a^n$. The order of a functional refers to the divided-difference convention of Theorem~\ref{p:thmc}.

{\samepage
\begin{introtheorem}
For arbitrary compactly supported mass-one bounded measures over $C$, the algebraic free product of the continuous function algebras embeds in a non-Archimedean Banach algebra with a norm-one free product expectation. Each embedding has norm equal to the norm of the corresponding measure. For finitely many laws $\mu_1,\ldots,\mu_r$ of finite order on compact sets with D-finite moment series, $\mu_1\boxplus\ldots\boxplus\mu_r$ has a compact realization of finite order if and only if at most $1$ of the $\mu_i$ is not a point mass.
\end{introtheorem}
\par}

The order and compact set for the sum are both free to vary. By choosing clopen indicators we obtain an obstruction even without D-finiteness of the original measures. For multiplication, rational maps of degree $2$ give genuine exceptions. In both problems we compare the local orders of conjugate inverse branches, without any positivity hypothesis.

As an example, $2$ free symmetric signs have individual laws supported on $2$ points. Their sum has central binomial coefficients as its even moments. Its series is algebraic and irrational, which excludes every compact realization of finite order. Their product has all positive moments zero. More surprisingly, $2$ copies of the Fibonacci moment sequence can give a nonconstant product law represented by a bounded measure. These examples explain the different roles played by addition and multiplication.

The paper is organized as follows. Sections 1-2 treat support, Poisson moments and the dimension problem for weighted translations. Sections 3-5 study root orbits, quadratic gaps and transfer matrices. Sections 6-7 treat finite order, logarithmic growth, joint moments and factorial ratios. Sections 8-10 construct free variables and study their sums and products. Section 11 returns to quantum permutations and Section 12 describes the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Support and Poisson moments}
\label{p:poisson}

Fix a prime $p$. We use $C=\mathbb C_p$, the completion of an algebraic closure of $\mathbb Q_p$, with $v=v_p$, $v(p)=1$, $v(0)=+\infty$ and $|x|=p^{-v(x)}$. A sequence $(m_n)_{n\ge0}$ specifies a linear functional $L$ on $C[x]$ by $L(x^n)=m_n$. A bounded realization on a compact nonempty $E\subset C$ is a continuous extension of $L$ to the continuous functions $C(E,C)$ with the supremum norm. We use the notation $\mu(f)=\int_E f\,d\mu$ for this extension. When $m_0=1$, the linear form $L$ is a law over $C$, and the measure $\mu$ has mass $1$. We write $\delta_a(f)=f(a)$ for the point mass at $a$.

For a continuous map $S$ the pushforward is $(S_*\mu)(f)=\mu(f\circ S)$. We can compare measures on different compact sets by pushing both forward into their union. Multiplication by a continuous function $P$ means $(P\mu)(f)=\mu(Pf)$. For the translation $T(x)=x+1$, a nonconstant polynomial $P$ with zero set $Z(P)$ and $t\in C^\times$, we are interested in
$$P\mu=tT_*\mu$$
Every orbit under integer translations has closure $x+\mathbf Z_p$. To compare both sides we may therefore enlarge $E$ to the compact set $E+\mathbf Z_p$. The main point in this section is that each orbit closure carrying part of a solution must contain a zero of $P$. The discrete calculation uses the cycles induced by a small translation on a finite partition.

The norm of a bounded measure on a compact subset of $C$ is the supremum of the absolute values of its masses on clopen balls. Indeed, locally constant functions are uniformly dense, and a finite partition into sufficiently small balls computes their integrals.

{\samepage
\begin{lemma}\label{p:cycle}
Suppose $Y\subset C$ is compact, $h\in C^\times$, and $Y+h=Y$. Let $\nu$ be a bounded measure on $Y$ satisfying $(x\to x+h)_*\nu=W\nu$, where $W$ is continuous and
$$\sup_{x\in Y}\left|\frac{W(x)}{w}-1\right|\le\varepsilon<1$$
for some $w\in C^\times$. Then $\nu=0$.
\end{lemma}
\par}

\begin{proof}
Translation preserves the norm. Multiplication by $W$ scales it by $|w|$, as is seen by also multiplying by $1/W$. We may therefore take $|w|=1$. Put $M=\|\nu\|$. For every positive integer $k$, the $k$-fold translation has weight $\prod_{j=0}^{k-1} W(x-jh)$, differing from $w^k$ by at most $\varepsilon$.

Take a relative closed ball $D$ of positive radius $r\le |h|$. Let $k$ be the least power of $p$, including $1$, for which $|kh|\le r$. Then $D+kh=D$. If $|w-1|=1$, reduction to the residue field gives $|w^k-1|=1$. Applying the iterated identity to $D$ gives $|\nu(D)|\le\varepsilon M$.

If $|w-1|<1$, put $\eta=\max(\varepsilon,|w-1|,p^{-1})<1$. The ball $D$ partitions into finitely many relative closed balls of radius $|pkh|$. Translation by $kh$ permutes them in cycles of length $p$, since $|jkh|=|kh|$ for $1\le j<p$. Consecutive masses differ by at most $\eta M$, using $|w^k-1|\le |w-1|$. Their sum over a cycle has absolute value at most $\eta M$, since $|p|=p^{-1}$. Thus $|\nu(D)|\le\eta M$. In either case the bound is uniform in $D$, forcing $M=0$.
\end{proof}

Away from the zeros of $P$ we can iterate the shift until the weight varies sufficiently little on a whole ball. The preceding lemma then excludes that ball from the support.

{\samepage
\begin{proposition}\label{p:descent}
Suppose $E$ is compact and $\mu$ on $E$ satisfies $P\mu=t T_*\mu$ with $t\ne0$. Then $\mu$ is supported on $Z(P)+\mathbf Z_p$.
\end{proposition}
\par}

\begin{proof}
Work on the compact translation-invariant set $X=E+\mathbf Z_p$ after extension by zero. For $x\in X$ outside the indicated cosets, no point of $x+\mathbf Z_p$ is a zero of $P$. By uniform continuity and the positive minimum of $|P|$ on this coset, choose $l\ge0$ and $\varepsilon<1$ such that
$$\left|\frac{P(y-j)}{P(x-j)}-1\right|\le\varepsilon \quad(j\in\mathbb Z,\ |y-x|\le p^{-l},\ y\in X)$$
The relative closed ball $Y$ of this radius around $x$ is invariant under translation by $N=p^l$. Iteration gives
$$(T^N)_*\mu=W\mu,\qquad W(y)=t^{-N}\prod_{j=0}^{N-1}P(y-j)$$
On $Y$ we have $|W(y)/W(x)-1|\le\varepsilon$. Lemma~\ref{p:cycle} applied to the restriction to $Y$ gives zero. Every clopen subset of the complement is covered by finitely many such balls. This proves the support statement, since a continuous function vanishing on the indicated cosets is uniformly small sufficiently close to them.
\end{proof}

For the linear weight $P(x)=x$ we recover the Poisson equation. Let $p_t$ be the Poisson law of parameter $t\in C$. Its moments are the Touchard polynomials $B_n(t)=\sum_k S(n,k)t^k$, where $S(n,k)$ counts partitions of $n$ points into $k$ blocks. To pass from polynomials to measures we need an approximation argument.

Polynomials are dense in $C(E,C)$ for every compact $E\subset C$, the order-zero case of non-Archimedean approximation \cite{AS}. Here is a quick proof. On any nonsingleton compact set of diameter $d$, select points $a,b$ at distance $d$ and scale by $(x-a)/(b-a)$. The resulting set in the unit ball has only finitely many residues. Interpolation on these residues gives a polynomial over the valuation ring equal modulo the maximal ideal to the indicator of a chosen residue. Its $p^n$-th powers converge uniformly to that indicator, by compactness and
$$|(1+u)^p-1|\le\max(p^{-1}|u|,|u|^p)\qquad (|u|<1)$$
Repeat within each residue class, using the previous indicators to extend by zero. This procedure reaches any prescribed positive mesh in finitely many steps, because a finite ball cover at that mesh bounds the number of nontrivial splittings needed. Locally constant functions are therefore in the uniform closure.

We can now decide when the Poisson moments extend from polynomials to continuous functions.

{\samepage
\begin{theorem}\label{p:poissonthreshold}
For $t\in C$, the moments $B_n(t)$ of $p_t$ have a compactly supported bounded realization exactly when $v(t)\ge1/(p-1)$. The measure is then unique, has norm $1$ and is supported on $\mathbf Z_p$. In particular no compact subset of $C$ supports a bounded measure with the Bell moments $B_n(1)$.
\end{theorem}
\par}

\begin{proof}
Define a law $L$ by $L((x)_n)=t^n$, with $(x)_n=x(x-1)\ldots(x-n+1)$ and $(x)_0=1$. The Stirling expansion gives $L(x^n)=B_n(t)$, so $L=p_t$. Since $x(x-1)_n=(x)_{n+1}$, we have
$$L(x f(x))=tL(f(x+1))$$
by testing on $f(x)=(x-1)_n$. A representing measure on $E$ therefore satisfies $x\mu=tT_*\mu$ by polynomial density on $E+\mathbf Z_p$. If $t=0$ the answer is $\delta_0$. Otherwise Proposition~\ref{p:descent} forces support on $\mathbf Z_p$.

To finish, recall the computation in \cite{OB}. Mahler's theorem \cite{mah} gives an orthonormal basis $\binom{x}{n}$ for the space of continuous $C$-valued functions on $\mathbf Z_p$, so the functional is bounded precisely when the sequence $b_n=p_t(\binom{x}{n})=t^n/n!$ is bounded, and its norm is the supremum of these absolute values. Writing $s_p(n)$ for the sum of the base-$p$ digits, we have
$$v\left(\frac{t^n}{n!}\right)=n\left(v(t)-\frac1{p-1}\right)+\frac{s_p(n)}{p-1}$$
At and above the threshold these valuations are $\ge0$, with equality at zero. Below the threshold take $n=p^j$ and let $j$ grow. This proves the equivalence and norm assertion. Uniqueness follows from polynomial density on the union of any $2$ proposed supports.
\end{proof}

The total mass now gives a coordinate on the space of solutions whenever it is nonzero.

{\samepage
\begin{corollary}
The space of bounded compactly supported solutions of $x\mu=tT_*\mu$ has dimension $1$ for $v(t)\ge1/(p-1)$ and zero otherwise. The same threshold characterizes compact realization of the moments of $a+bX$ for a formal Poisson variable $X$ of parameter $t$, $a\in C$, $b\in C^\times$.
\end{corollary}
\par}

\begin{proof}
The shift equation forces $\mu((x)_n)=t^n\mu(1)$, so a zero-mass solution vanishes. For the final assertion apply the affine homeomorphism and its inverse.
\end{proof}

For $v(t)>1/(p-1)$ one can also use the norm-convergent expansion
$$p_t=e^{-t}\sum_{j\ge0}\frac{t^j}{j!}\delta_j$$
At equality the unnormalized coefficients have the same absolute value at all indices $j=p^k$. Thus at the threshold the individual terms do not tend to zero in measure norm.

For a general polynomial the mass is only the first of several initial values. Let $P$ be monic of degree $d\ge1$ with all its roots in $\mathbf Z_p$. By a polynomial solution at $t$ we mean a linear functional $L$ on $C[x]$ satisfying
$$L(Pf)=tL(f(x+1))$$
for every polynomial $f$. A polynomial solution need not be bounded. Substituting $f=x^n$ gives $L(x^{n+d})$ in terms of earlier moments. Hence the vector
$$c=(L(1),L(x),\ldots,L(x^{d-1}))^t$$
is arbitrary and determines the solution uniquely. The superscript on a vector denotes transpose. If the functional is bounded on $\mathbf Z_p$, the extension satisfies the same identity on continuous functions by polynomial approximation.

There is an exact dimension test using only this forward recursion. Its point is that one can let the initial vector vary when making finite tests. For example, suppose we can solve through each degree with the same bound, always with a unit initial vector. Does this give a single nonzero bounded solution? One must take some care because the unit ball of $C$ is not compact.

Write $L_c$ for the polynomial solution and define rows $b_n$ by
$$b_n c=L_c\left(\binom{x}{n}\right)$$
Form a matrix $D_N$ by appending $b_0,\ldots,b_N$ under $I_d$. Put $\Delta_0(N)=1$ and let $\Delta_j(N)$ be the largest absolute value of a $j$-rowed square minor of $D_N$. We include $I_d$ so that these numbers are all at least $1$. Write
$$s_j(N)=\frac{\Delta_j(N)}{\Delta_{j-1}(N)}\qquad (1\le j\le d)$$
Thus the $s_j$ are real numbers. We use the maximum norm on all coordinate spaces.

{\samepage
\begin{theorem}\label{p:minor}
The dimension of the space of bounded solutions on $\mathbf Z_p$ is
$$\#\{j\mid \sup_N s_j(N)<\infty\}$$
Each $s_j(N)$ increases in the weak sense with $N$, and $s_1(N)\ge\ldots\ge s_d(N)$. In particular a nonzero bounded solution exists exactly when the numbers $\Delta_d(N)/\Delta_{d-1}(N)$ stay bounded.
\end{theorem}
\par}

\begin{proof}
Fix $N$. Put an entry of largest absolute value in the upper left corner. Clear its column and row by additions with coefficients of absolute value at most $1$, then repeat on the smaller matrix. These operations and their inverses preserve maximum norms. They preserve the largest absolute value of the minors of each size, by multilinearity. Thus in an isometric basis $u_1,\ldots,u_d$ the formula is
$$\left\|D_N\sum_j x_j u_j\right\|=\max_j s_j(N)|x_j|$$
Indeed the pivot sizes decrease and their first $j$ factors have product $\Delta_j(N)$. In particular $s_j(N)$ is the least possible norm of the restriction of $D_N$ to a subspace of dimension $d-j+1$. The last $d-j+1$ basis vectors give this value and any such subspace meets the span of the first $j$ vectors nontrivially. Adding rows increases each of these minima.

Suppose the first $k$ sizes tend to infinity and the others are bounded by $M$. A subspace of bounded solutions admits a common bound for $\|D_N c\|$ on its unit ball. Indeed take a basis and use equivalence of norms in finite dimension. Thus its dimension is at most $d-k$ by the minimum formula. This proves the assertion if $k=d$, and if $k=0$ the whole space works.

For $0<k<d$ let $V_N$ be the span of the last $d-k$ basis vectors for $D_N$, and let $P_N$ be the corresponding coordinate projection. For $n\ge N$ and $v\in V_n$ we have $\|D_N v\|\le M\|v\|$, whence
$$\|v-P_N v\|\le\frac{M}{s_k(N)}\|v\|$$
Choose $N_0$ so that the quotient is strictly below $1$ thereafter. The map $P_N:V_{N+1}\to V_N$ is then an isometry, hence onto. Starting with any $v_{N_0}\in V_{N_0}$ lift uniquely to $v_{N+1}$ from $v_N$ at each step. The norms are constant and successive differences tend to zero. Completeness and the ultrametric inequality give a limit $v$ of the same norm. For each fixed $j$, passage to the limit gives $\|D_j v\|\le M\|v\|$. By Mahler's theorem this linear isometric lifting produces $d-k$ independent bounded solutions.
\end{proof}

For the quadratic $P=x(x-a)$ the rows can be computed without converting between powers and binomial polynomials. Write $u_n=L((x)_n)$, so $u_0,u_1$ are free. Taking $f=(x-1)_{n-1}$ gives
$$u_{n+1}=(a-n)u_n+t u_{n-1}\qquad(n\ge1)$$
Thus $b_n$ is the row taking the initial pair to $u_n/n!$. The determinant of the consecutive rows $b_n,b_{n+1}$ is $(-t)^n/(n!(n+1)!)$, but the dimension test uses all pairs. More precisely, once the row norms become unbounded, the remaining question is whether
$$\sup_{N\ge1}\frac{\max_{0\le i<j\le N}|\det(b_i,b_j)|}{\max_{0\le j\le N}\|b_j\|}<\infty$$
Here $b_0,b_1$ already give the identity. If the supremum is finite we have dimension $1$, and otherwise dimension $0$.

The same rows have a differential interpretation. Write $u=1+z$ and $\theta=u\,d/du$. For a linear form $L$ on $C[x]$ define its Amice transform by
$$y(1+z)=L((1+z)^x)=\sum_{n\ge0} L\left(\binom{x}{n}\right)z^n$$
We apply $L$ coefficient by coefficient. Thus the definition makes sense even for an unbounded functional.

{\samepage
\begin{proposition}\label{p:amice}
The Amice transform identifies the polynomial solutions of $P L=tT_* L$ with the formal solutions at $u=1$ of
$$P(\theta)y=tuy$$
It identifies bounded measures solving the equation on $\mathbf Z_p$ isometrically with solutions having bounded coefficients, with the supremum norm on the coefficients.
\end{proposition}
\par}

\begin{proof}
The binomial polynomials form a basis, so every series comes from a unique linear form. The identities
$$\theta u^x=xu^x,\qquad u^{x+1}=u\,u^x$$
give the equivalence on this basis. In particular $\theta^j y(1)=L(x^j)$ gives the initial data. The norm assertion follows from the orthonormal basis theorem of Mahler~\cite{mah} and the interpolation theory of Amice~\cite{Am}.
\end{proof}

Bounded coefficients are equivalent to boundedness on $|u-1|<1$, by taking Gauss norms on discs of radii tending to $1$. For a measure on $a+\mathbf Z_p$ apply the transform after translation to $\mathbf Z_p$, replacing $P(\theta)$ by $P(a+\theta)$. For $P=x$ and mass $1$ the solution is $\exp(tz)$. The coefficient test gives exactly $v(t)\ge1/(p-1)$ by Legendre's formula.

The minors use only finite calculations at each stage. Can we recognize full dimension from the roots and the absolute value of $t$ alone?

\section{Weights and initial data}

We first remove the restriction to a simple root at zero. A direct sum of weighted atoms need not converge in measure norm at the critical valuation. We can instead normalize each finite sum to have mass $1$ and test convergence on continuous functions.

{\samepage
\begin{proposition}\label{p:repeated}
For $m\ge1$ the space of bounded measures on $\mathbf Z_p$ satisfying $x^m\mu=t T_*\mu$ is zero if $v(t)<m/(p-1)$ and one dimensional otherwise. In the latter case the unique solution of mass $1$ is the weak limit of the normalized sums
$$\mu_N=\frac{1}{Z_N}\sum_{j=0}^{N-1}\frac{t^j}{(j!)^m}\delta_j, \qquad Z_N=\sum_{j=0}^{N-1}\frac{t^j}{(j!)^m}$$
as $N=p^k$ tends to infinity.
\end{proposition}
\par}

\begin{proof}
For $t=0$ the result follows directly from support at zero. Otherwise iteration gives $(x)_n^m\mu=t^n(T^n)_*\mu$. The norm of $(x)_n$ on $\mathbf Z_p$ is $|n!|$, so a nonzero measure requires $|t|^n\le|n!|^m$ for all $n$. Legendre's formula gives the stated necessary inequality. Assume it holds and set $q=p^{-m/(p-1)}<1$. For every $j\ge1$ the digit-sum formula gives
$$\left|\frac{t^j}{(j!)^m}\right|\le p^{-m s_p(j)/(p-1)}\le q$$
In particular $|Z_N|=1$ and $\|\mu_N\|=1$. All intermediate atoms cancel in the equation, leaving
$$x^m\mu_N-tT_*\mu_N=-\frac{t^N}{Z_N((N-1)!)^m}\delta_N$$
whose norm is at most $q|N|^m$.

We give a stability argument that also proves uniqueness. Consider any uniformly norm-bounded sequence of measures $\nu_i$ of mass $0$ such that $\|x^m\nu_i-tT_*\nu_i\|\to0$. Put
$$M=\sup_{\|f\|_\infty\le1}\limsup_{i\to\infty}|\nu_i(f)|, \qquad f\in C(\mathbf Z_p,C)$$
Uniform boundedness and density allow the supremum to be taken over locally constant functions, hence over ball indicators. For each fixed $j$ iteration gives $(x)_j^m\nu_i-t^j(T^j)_*\nu_i\to0$ in norm, by successively translating and multiplying by fixed polynomials. Fix $l\ge1$ and $D_j=j+p^l\mathbf Z_p$, $0\le j<p^l$. For $j>0$ the factors of $(x)_j$ on $D_j$ have the same absolute values as $j,j-1,\ldots,1$. Testing the iterated relation against $1_{D_j}(x)/(x)_j^m$, extended by zero, gives
$$\nu_i(D_j)=\int_{D_0}\frac{t^j}{\prod_{a=1}^j(x+a)^m}\,d\nu_i(x)+o(1)$$
The integrand extended by zero has norm at most $q$, so $\limsup_i|\nu_i(D_j)|\le qM$. The same bound follows on $D_0$ from the zero mass. Taking the supremum gives $M\le qM$ and hence $M=0$.

A constant sequence now proves uniqueness at fixed mass. Applying the argument to differences of arbitrary pairs of subsequences of $\mu_{p^k}$ shows that the values on each continuous test function form a Cauchy sequence. Completeness of $C$ gives a bounded limiting functional of mass $1$. The vanishing defect proves the equation.
\end{proof}

Under Proposition~\ref{p:amice} this is the Bessel equation
$$\theta^m y=\lambda^m u y,\qquad \lambda^m=t$$
At the threshold $v(\lambda)=1/(p-1)$. This includes the normalization $\lambda=\pi$ with $\pi^{p-1}=-p$. Compare the Bessel equation studied by Dwork~\cite{Dw} for $m=2$ and the hypergeometric equations of Sperber~\cite{Sp} in higher rank. On the disc about $1$ the bounded solution with $y(1)=1$ satisfies
$$\sup_{n\ge1}|[z^n]y(1+z)|\le p^{-m/(p-1)}$$
Indeed the atom at zero contributes nothing to positive binomial moments and the other weights satisfy this bound uniformly in $N$.

The program \texttt{padic\_check.py} checks the defect at the final atom, the digit valuations and the recurrence for the translated weights. The mass normalization above also covers the critical valuation.

We can now remove the factor that is nonzero on a chosen coset. The valuation of the constant left over by this operation is measured with real Haar probability.

{\samepage
\begin{lemma}\label{p:cob}
For $Q\in C[s]$ with no zero on $\mathbf Z_p$, there are $c\in C^\times$ and a continuous $H:\mathbf Z_p\to C^\times$ satisfying
$$\frac{H(s)}{H(s-1)}=\frac{Q(s)}{c},\qquad v(c)=\int_{\mathbf Z_p}v(Q(s))\,ds$$
where the integral uses normalized real Haar measure.
\end{lemma}
\par}

\begin{proof}
By compactness choose $m\ge0$ such that for $s-s'\in p^m\mathbf Z_p$ one has $|Q(s)/Q(s')-1|\le\varepsilon<1$. Put $L=p^m$ and choose any $c$ with $c^L=\prod_{i=1}^L Q(i)$. This gives the displayed valuation. For integers $n\ge0$ set $H(0)=1$ and $H(n)=c^{-n}\prod_{i=1}^n Q(i)$. Define, for $k\ge m$,
$$R_k(s)=c^{-p^k}\prod_{i=1}^{p^k} Q(s+i),\qquad \delta_k=\sup_{s\in\mathbf Z_p}|R_k(s)-1|$$
A permutation of the residues modulo $p^m$ shows that $\delta_m\le\varepsilon$, and the product over consecutive blocks shows $\delta_k\le\varepsilon$. The polynomial $Q$ is Lipschitz with a positive minimum absolute value on $\mathbf Z_p$, so
$$\left|\frac{R_k(s+jp^k)}{R_k(s)}-1\right|\le A p^{-k}\qquad (0\le j<p)$$
for a fixed real $A$. Indeed the bound holds factor by factor, and all factor ratios are units. Comparing the product of the $p$ successive blocks with $R_k(s)^p$ gives
$$\delta_{k+1}\le \max\{A p^{-k},p^{-1}\delta_k,\delta_k^p\}$$
Since $\varepsilon<1$, this implies $\delta_k\to0$. The absolute value of $H(n)$ depends only on the residue of $n$ modulo $L$, and $|H(n')/H(n)-1|\le\delta_k$ for $n,n'\ge0$ congruent modulo $p^k$, by concatenation of blocks. Thus $H$ extends continuously, is bounded away from zero, and satisfies the identity by density.
\end{proof}

We apply the change of weight separately on each root coset.

{\samepage
\begin{theorem}\label{p:separated}
Let $t\ne0$. All compactly supported bounded solutions of $P\mu=tT_*\mu$ are supported on $Z(P)+\mathbf Z_p$. Suppose distinct roots lie in distinct cosets. At each root $a$ of multiplicity $m_a$ set $Q_a(s)=P(a+s)/s^{m_a}$ and $b_a=\int_{\mathbf Z_p}v(Q_a(s))\,ds$, with real Haar probability. Each coset with $v(t)\ge b_a+m_a/(p-1)$ contributes one independent generator, and these generators form a basis.
\end{theorem}
\par}

\begin{proof}
Proposition~\ref{p:descent} gives the first assertion. The finitely many disjoint cosets are clopen in their union and invariant under $T$. Translate the component at $a$ to $\mathbf Z_p$, denoting it by $\nu$. Its equation reads $s^{m_a}Q_a(s)\nu=tT_*\nu$. Take $H,c$ from Lemma~\ref{p:cob} for $Q_a$. For $\rho=H\nu$ one obtains
$$s^{m_a}\rho=t\frac{H(s)}{Q_a(s)H(s-1)}T_*\rho=\frac{t}{c}T_*\rho$$
The change of weight is invertible on bounded measures. By Proposition~\ref{p:repeated} the dimension on this coset is exactly one when $v(t)-b_a\ge m_a/(p-1)$ and zero otherwise. A generator is obtained by translating $H^{-1}$ times the mass-one measure of Proposition~\ref{p:repeated} with parameter $t/c$ back to $a+\mathbf Z_p$.
\end{proof}

The distance between $2$ root cosets can already affect the answer for a quadratic.

{\samepage
\begin{remark}
For $P(x)=x(x-\alpha)$ with $\alpha$ integral and residue outside $\mathbb F_p$, both averages vanish. The dimension jumps from zero to $2$ at the Poisson threshold. If $0<v(\alpha)<1$, the $2$ cosets are still disjoint. For $s\in p\mathbf Z_p$ one has $v(s\pm\alpha)=v(\alpha)$, while on units the valuation is zero. Both thresholds therefore increase by $v(\alpha)/p$.
\end{remark}
\par}

There is a useful way of comparing equations with different parameters. For the rest of this section let $P$ be monic of degree $d$ with roots in $\mathbf Z_p$. A measure solving the equation at $t$ multiplied by $(1+z)^x$ becomes a solution at $t(1+z)$. The binomial series has norm at most $1$ on $\mathbf Z_p$ when $|z|<1$. This change of parameter acts on the entire solution space.

For an indeterminate $s$ use the same moment recursion as in Section~\ref{p:poisson}, writing $L_{s,c}$ for the functional with initial column $c$. Introduce matrices $U_n(s)$ by the rule
$$U_n(s)c=\left(L_{s,c}\left(x^r\binom{x}{n}\right)\right)_{0\le r<d},\qquad U(z,s)=\sum_{n\ge0}U_n(s)z^n$$
All entries of $U_n(s)$ are polynomials in $s$, and $U_0(s)=I_d$. On matrices we use the maximum absolute value of the entries. We say that the equation has full dimension at $t$ if all $d$ independent initial data give bounded measures on $\mathbf Z_p$.

{\samepage
\begin{lemma}\label{p:transport}
For $t\ne0$, full dimension at $t$ is equivalent to the estimate
$$\sup_{n,j\ge0}|t|^j\left\|[s^j]U_n(s)\right\|<\infty$$
In particular, full dimension depends on $t$ only through its absolute value.
\end{lemma}
\par}

\begin{proof}
By Mahler's theorem full dimension means $\sup_n\|U_n(t)\|<\infty$. Indeed the first rows suffice in one direction, and the functions $x^r\binom{x}{n}$ are bounded by $1$ in the other. The coefficient estimate therefore implies full dimension.

For the converse, observe that the generating function for each row has the factor $(1+z)^x$ under the functional. Applied to $Pf$ with this factor, the recursion brings out one extra factor $1+z$ after translation. By uniqueness on polynomials we get
$$L_{s,c}((1+z)^x f(x))=L_{s(1+z),U(z,s)c}(f(x))$$
This is a formal identity, with only finitely many terms contributing to each coefficient. Applying it twice yields
$$U(y+z+yz,s)=U(y,s(1+z))U(z,s)$$
To use this identity we must also control the inverse of $U(z,t)$.

Write $P=x^d+\sum_{j<d}q_j x^j$. The first $d$ moments after multiplication by $x$ are given by the matrix
$$D(s)c=(c_1,\ldots,c_{d-1},s c_0-\sum_{j<d}q_jc_j)^t$$
Here we index from zero. By differentiation in $z$ one obtains
$$(1+z)\frac{\partial U}{\partial z}=D(s(1+z))U$$
Indeed, the last coordinate uses the recursion for $P$ with the new parameter. The trace of $D$ is $-q_{d-1}$ for $d\ge2$ and $s-q_0$ for $d=1$. The logarithmic derivative of the determinant gives
$$\det U(z,s)=\begin{cases}(1+z)^{-q_{d-1}}&d\ge2\\ (1+z)^{-q_0}\exp(sz)&d=1\end{cases}$$
In the first case the exponent lies in $\mathbf Z_p$, so the determinant and its reciprocal have bounded coefficients. In the second case full dimension implies $v(t)\ge1/(p-1)$ by translation and Theorem~\ref{p:poissonthreshold}. Thus the same boundedness holds at $s=t$. Taking the adjugate proves the required bound on the inverse.

Return to the composition identity. The substitution $z\to y+z+yz$ preserves boundedness of coefficients because it has integral coefficients and zero constant term. Consequently the coefficients in both variables of
$$U(y,t(1+z))=U(y+z+yz,t)U(z,t)^{-1}$$
are uniformly bounded. For each fixed $n$ the coefficient of $y^n$ on the left is a polynomial in $z$. Replacing $z$ by $z-1$ in this polynomial cannot increase its coefficient norm. This gives a uniform bound on the coefficients of $U_n(tz)$, as claimed.
\end{proof}

One consequence is that a multiple root prevents full dimension. Indeed, the terms of degree zero in $s$ would give full dimension for $P\mu=0$. At a multiple root $a$ this equation has the polynomial solution $f\to f'(a)$, which is unbounded on $\mathbf Z_p$. The polynomials $\binom{x-a}{p^k}$ have norm $1$ and their derivatives at $a$ have absolute value $p^k$. What happens if the difference of $2$ roots is a nonzero integer?

We can make the test completely explicit when the roots $a_1,\ldots,a_d$ lie on distinct integer orbits. This means $a_i-a_j\notin\mathbb Z$ for $i\ne j$. Write
$$w_{ij}=\frac{t^j}{\prod_{h=1}^jP(a_i+h)},\qquad w_{i0}=1$$
The condition on the roots keeps every denominator nonzero. We do not require convergence of the series of atoms with these weights.

{\samepage
\begin{theorem}\label{p:allrows}
Let $P$ be monic with $d$ roots in $\mathbf Z_p$ on distinct integer orbits, and let $t\ne0$. All polynomial solutions of $P\mu=t T_*\mu$ are bounded on $\mathbf Z_p$ if and only if
$$\inf_{1\le i\le d,\ j\ge0}\left(jv(t)-\sum_{h=1}^jv(P(a_i+h))\right)>-\infty$$
Equivalently, the $d$ rows of weights $w_{ij}$ are bounded. This includes the critical valuation $v(t)=d/(p-1)$.
\end{theorem}
\par}

\begin{proof}
Put $e(x)=(1,x,\ldots,x^{d-1})^t$. With a formal parameter $s$ make a matrix $F(s)$ whose $i$th column is
$$F_i(s)=\sum_{j\ge0}\frac{s^j e(a_i+j)}{\prod_{h=1}^jP(a_i+h)}$$
At zero we have an invertible Vandermonde matrix. Replacing $e$ by a polynomial $f$ in the sum gives a formal polynomial solution at $s$. Indeed the factor at $j=0$ vanishes on multiplication by $P$, and one factor cancels at each positive $j$. Applying the binomial weight to these $d$ solutions gives
$$U(z,s)=F(s(1+z))\,{diag}\left((1+z)^{a_i}\right)F(s)^{-1}$$
The equality holds coefficient by coefficient in the formal variables, so it requires no evaluation of $F$ at a boundary point.

Suppose first that the rows are bounded. All coefficients of $F(ts)$ are then bounded. To obtain the same property for the inverse, differentiate each column using the recursion. We get
$$sF'(s)=D(s)F(s)-F(s)\,{diag}(a_i)$$
For $d\ge2$ the $2$ traces agree, since $\sum_i a_i=-q_{d-1}$. Thus $\det F(s)=\det F(0)$. For $d=1$ the determinant is $\exp(s)$ and boundedness of the weights is exactly $v(t)\ge1/(p-1)$. In both cases the adjugate formula gives bounded coefficients of $F(ts)^{-1}$. The formula for $U(z,ts)$ now gives a uniform bound on its coefficients in the $2$ variables, proving sufficiency by Lemma~\ref{p:transport}.

For necessity, a cancellation in the matrix product might seem to hide large weights. Fix $l\ge0$ and take the first row of the coefficient of $s^l$ in $U(z,ts)$. It is
$$\sum_{i=1}^d\sum_{j=0}^l w_{ij}(1+z)^{a_i+j}\, e_i^t [s^{l-j}]F(ts)^{-1}$$
Here $e_i$ is the $i$th coordinate vector. By the lemma, the coefficients in $z$ are bounded by a constant $M$ independent of $l$. They are the binomial moments of a row of finite atomic measures on $\mathbf Z_p$, with one term for each point $a_i+j$. By Mahler's theorem the measure norms are at most $M$. The points are all distinct, so a sufficiently small ball isolates any one atom. At $j=l$ we get
$$|w_{il}|\,\|e_i^t F(0)^{-1}\|\le M$$
The row multiplying each weight is fixed and nonzero. This gives the required bound for every $i,l$.
\end{proof}

This argument separates $2$ very different uses of a series of point masses. For a fixed $l$ the measure in the last paragraph has at most $d(l+1)$ atoms. The bound is uniform as $l$ grows, but the proof never takes a limit of these measures. Instead, to construct the solution for $c$, integrate $\binom{x}{n}$ by taking the first coordinate of $U_n(t)c$, then extend by the Mahler expansion. This works even if none of the infinite rows tends to zero.

In the confluent hypergeometric equation $P(\theta)y=tuy$ the indicial polynomial at $u=0$ is $P$. The Frobenius series for the distinct exponents of Theorem~\ref{p:allrows} are
$$y_i=u^{a_i}\sum_{j\ge0}w_{ij}u^j,\qquad (y_i,\theta y_i,\ldots,\theta^{d-1}y_i)^t=u^{a_i}F_i(tu)$$
Indeed $P(a_i+j)w_{ij}=tw_{i,j-1}$ for $j>0$. Here $u^{a_i}$ is initially a formal power. If $w_{ij}\to0$ as $j\to\infty$, the binomial determination of $u^{a_i}$ near $1$ gives the Amice transform of the convergent sum of atoms. Boundedness alone does not permit substitution at $u=1$. The matrix $U$ avoids this substitution.

\section{Root orbits and digit graphs}

When distinct roots lie in the same coset we can no longer treat them separately. For a coset $A=a+\mathbf Z_p$ meeting $Z(P)$ write
$$\beta_A=\int_{\mathbf Z_p}v(P(a+s))\,ds$$
This is finite, since each root in $A$ contributes $\sum_{j\ge1}p^{-j}=1/(p-1)$ with its multiplicity and the remaining factor has locally constant valuation. An integer orbit means a class modulo the ordinary integers $\mathbb Z$, a finer relation than membership in $A$.

{\samepage
\begin{theorem}\label{p:cluster}
For $t\ne0$ the space of bounded solutions supported on $A$ vanishes if $v(t)<\beta_A$. If all roots in $A$ lie on one integer orbit, the dimension is one whenever $v(t)\ge\beta_A$. Suppose every difference $\gamma$ between roots in $A$ from different integer orbits satisfies
$$v(\gamma+n)=o(|n|_\infty)\quad(n\in\mathbb Z,\ |n|_\infty\to\infty)$$
where $|\cdot|_\infty$ is the usual absolute value. If $v(t)>\beta_A$, the dimension is the number of integer orbits of these roots.
\end{theorem}
\par}

\begin{proof}
Translate to $\mathbf Z_p$. By Lemma~\ref{p:cob} remove the nonvanishing factor as in the proof of Theorem~\ref{p:separated}. Thus we may take $P(x)=\prod_{i=1}^d(x-a_i)$ with $a_i\in\mathbf Z_p$ and threshold $d/(p-1)$, counting repetitions and using the adjusted $t$. Iterating the equation and using $\sup_{x\in\mathbf Z_p}|(x-a_i)_n|=|n!|$ gives $|t|^n\le|n!|^d$ for any nonzero solution. This proves necessity.

To move one root, write $P=(x-b)Q$ and $\widetilde P=(x-b-1)Q$. Multiplication by $x-b$ takes solutions for $P$ to solutions for $\widetilde P$. Its inverse on these spaces is $\nu\to t^{-1}(T^{-1})_*(Q\nu)$. Indeed multiplication of this last expression by $x-b$ gives $t^{-1}(T^{-1})_*(\widetilde P\nu)=\nu$, and multiplication by $Q$ gives the required equation for the inverse image. In the other order the composition is $t^{-1}(T^{-1})_*(P\mu)=\mu$. Thus any finite number of integer shifts of individual roots preserves dimension. Move all roots in an orbit to a single representative. The one-orbit assertion follows from Proposition~\ref{p:repeated}.

For the last assertion use one representative $b$ per orbit, repeated with the appropriate multiplicity. The sublinear approximation condition is invariant under integer shifts. It holds, for example, for algebraic differences. Indeed for an algebraic difference $\gamma$ and $n\in\mathbb Z$ with $\gamma+n\ne0$,
$$v(\gamma+n)\le C_0\log(2+|n|_\infty)$$
In fact an integral minimal polynomial for $\gamma$ evaluated at $-n$ is a nonzero integer of polynomial growth. Factoring out $-n-\gamma$ in its value leaves a $p$-integral factor by polynomial subtraction. Use the maximum constant for the finitely many differences.

For each representative $b$ consider the measure
$$\rho_b=\sum_{j\ge0} w_{b,j}\delta_{b+j},\qquad w_{b,j}=\frac{t^j}{\prod_{i=1}^j P(b+i)}$$
There are no zeros in the denominator. For each factor the valuation sum counts integers in one residue class at each level $p^k$, at most $j/p^k+1$ at that level, and the maximum possible level is $o(j)$ by the sublinear approximation condition, using the maximum over $1\le i\le j$ and the elementary bound $v(i)\le\log_p j$ for identical roots. Thus the denominator has valuation at most $d j/(p-1)+o(j)$. The strict inequality gives $w_{b,j}\to0$. Translation checks the equation and the limiting mass of balls shrinking to $b$ is one for $\rho_b$ and zero for all the other series, by norm convergence. Hence these solutions are independent.

To prove exhaustion define the local norm $M(x)=\inf_{l\ge0}\|\mu|_{x+p^l\mathbf Z_p}\|$. On every clopen ball $B$ the supremum of $M(x)$ for $x\in B$ is the restriction norm. Indeed any strict upper bound on the supremum bounds restriction norms on a finite disjoint refinement by compactness. Continuity of $P$ gives
$$|P(x)|M(x)=|t|M(x-1)$$
by restriction to shrinking balls, including at a zero of $P$. Suppose $M(x)>0$ and $x$ lies on none of the forward orbits. Iteration for $N=p^k$ gives
$$\sum_{j=0}^{N-1}v(P(x-j))\ge N v(t)-O_x(1)$$
because $M(x-N)$ is bounded by the full norm. For each root the contribution through level $k$ is exactly $\sum_{l=1}^k p^{k-l}$. Above level $k$ only one index can contribute per root. Consequently for every sufficiently large $k$ there is a pair $(b_k,j_k)$ with $0\le j_k<p^k$ and $v(x-b_k-j_k)\ge\eta p^k$ for a fixed $\eta>0$. At $2$ consecutive levels different centers would have mutual valuation $o(p^k)$ by the sublinear approximation condition and the bound $|j_{k+1}-j_k|_\infty<p^{k+1}$. $2$ distinct centers with the same representative have valuation of their difference at most $k$. Thus the centers eventually coincide and $x$ equals $1$ of them, a contradiction.

Now $M(b+j)=|w_{b,j}|M(b)$ by the recurrence. Only finitely many points have $M$ above any given positive bound. On balls shrinking to a given point, the supremum of $M$ away from that point tends to zero. Differences of nested ball masses are bounded by this supremum on the intervening clopen sets. The masses therefore have limits. Subtract the linear combination of the $\rho_b$ given by the limits at $b$. For the residual solution all such limits at $b$ vanish, and the same local norm argument shows $M(b)=0$: masses of subballs containing $b$ approach zero and those avoiding it are uniformly small. The recurrence and exhaustion of the possible points now give the zero measure.
\end{proof}

In terms of exponents, Theorem~\ref{p:cluster} imposes the $p$-adic non-Liouville condition on the differences between distinct integer orbits. Indeed for $\gamma\in\mathbf Z_p-\mathbb Z$ the $2$ series
$$\sum_{n\ge0}\frac{z^n}{n+\gamma},\qquad \sum_{n\ge0}\frac{z^n}{n-\gamma}$$
both have radius $1$ exactly under our sublinear condition. For this formulation of the non-Liouville condition see Kedlaya~\cite{Ke}. The earlier logarithmic bound used by Clark~\cite{Cl}, imposed for both signs, suffices.

The sublinear assumption is strictly weaker than algebraicity. For each $\varepsilon>0$ the set of $\gamma\in\mathbf Z_p$ with $v(\gamma+n)\ge\varepsilon |n|_\infty$ for a given nonzero $n$ has Haar probability at most $p^{-\varepsilon |n|_\infty}$. Summing the tails and intersecting over positive rational $\varepsilon$ proves the sublinear approximation condition almost everywhere.

At the critical valuation, a smaller translation step allows us to treat several integer orbits forming a complete grid without any decay argument.

{\samepage
\begin{theorem}\label{p:grid}
Let $m\ge1$ with $p\nmid m$. Suppose the multiset of roots on $A$, considered modulo $\mathbb Z$ with multiplicities, is invariant under addition of $1/m$. Translate to $\mathbf Z_p$ and remove the nonvanishing factor as in Theorem~\ref{p:cluster}, writing $t'$ for the resulting parameter. Select one representative $b$ per cycle of the root classes under addition of $1/m$, repeating it according to the common multiplicity. Set $Q(x)=\prod_b(x-b)$ and $e=\deg Q$. For $t\ne0$, the solution space on $A$ is isomorphic to the direct sum, indexed by $\lambda^m=t'$, of the solution spaces on $\mathbf Z_p$ of
$$\prod_b(x-mb)\,\nu=m^e\lambda T_*\nu$$
In particular, for a single cycle the dimension is $m$ if $v(t)\ge\beta_A$, and zero otherwise. This includes equality.
\end{theorem}
\par}

\begin{proof}
The cycles have length $m$ since the step has order $m$ modulo $\mathbb Z$. By shifting individual roots the reduced polynomial becomes $\prod_{j=0}^{m-1}Q(x-j/m)$. Let $S_a$ denote pushforward by translation through $a$. On bounded measures set $L=S_{-1/m} Q$, with $Q$ acting by multiplication. Commuting translations past multipliers gives
$$L^m=S_{-1}\prod_{j=0}^{m-1}Q(x-j/m)$$
The equation is precisely $L^m\mu=t'\mu$. The factors of $X^m-t'$ are distinct over $C$ since $t'\ne0$. Polynomial interpolation at its roots decomposes this kernel into the eigenspaces of $L$, without any finite-dimensional assumption. Each equation $Q\mu=\lambda S_{1/m}\mu$ becomes the displayed one under pushforward by $x\to mx$, an automorphism of $\mathbf Z_p$. For one cycle apply Proposition~\ref{p:repeated} after translation. The threshold is $v(t')/m\ge e/(p-1)$ since $v(m)=0$, as required.
\end{proof}

For odd $p$, $x(x-1/2)$ therefore gives dimension $2$ already at $v(t)=2/(p-1)$, whereas $x(x-1)$ gives dimension $1$ there. More generally, all polynomials with roots in the single grid $a+j/m$ for $0\le j<m$, of equal multiplicities and up to arbitrary integer shifts, have the same critical dimension $m$ on that coset.

The translation identities for the grids are checked by \texttt{padic2\_check.py}. To go beyond grids, consider again a single coset. After the change of weight and translation, use the monic polynomial $P$ of degree $d$ and the adjusted parameter $t$. We first explain what can be decided for an arbitrary set of roots.

By the isomorphism moving a root in the proof of Theorem~\ref{p:cluster}, the presence of $2$ roots on the same integer orbit, counting multiplicity, prevents dimension $d$. Indeed we can make them coincide and apply the multiple root observation after Lemma~\ref{p:transport}. For the rest of the discussion suppose therefore that the $a_i$ are distinct modulo $\mathbb Z$. Theorem~\ref{p:allrows} applies. To use it at $v(t)=d/(p-1)$ we count the carries in the individual rows.

Write $r_k(x)$ for the integer between $0$ and $p^k-1$ representing $x\in\mathbf Z_p$ modulo $p^k$. For $\gamma\in\mathbf Z_p-\mathbb Z$ and $j\ge0$ put
$$E_\gamma(j)=\#\{k\ge1\mid 0<r_k(\gamma)\le r_k(j)\}$$
This is finite since the representatives of $\gamma$ tend to infinity in the ordinary sense. The strict lower inequality matters when the roots agree modulo $p$.

{\samepage
\begin{lemma}\label{p:digitcost}
For $j\ge0$ the weight at $a_i+j$ has valuation
$$v(w_{ij})=j\left(v(t)-\frac{d}{p-1}\right)+\frac{d s_p(j)}{p-1}-\sum_{b\ne i}E_{a_b-a_i}(j)$$
where $b$ runs through the other root indices.
\end{lemma}
\par}

\begin{proof}
Among $1,\ldots,j$ there are $[j/p^k]$ full blocks of length $p^k$. Each contributes one solution of $h=\gamma\ (p^k)$. The final incomplete block contributes one exactly for the levels counted by $E_\gamma(j)$. Summing over $k$ gives
$$\sum_{h=1}^j v(h-\gamma)=v(j!)+E_\gamma(j)$$
For $\gamma=0$ the corresponding sum is just $v(j!)$. Apply Legendre's formula to the $d$ factorials in the denominator of $w_{ij}$.
\end{proof}

For rational differences we can carry out the test for all $j$ in a finite graph. We describe the graph for one row $i$. Use the ordinary base-$p$ digits of each difference $\gamma=a_b-a_i$ in $\mathbf Z_p$, starting with the units digit. For rational $\gamma$ the digits are eventually periodic. Indeed if $\gamma=u/v_0$ with $p\nmid v_0$, the step removing digit $c$ replaces $u$ by $(u-cv_0)/p$. The numerators are integers bounded in ordinary absolute value by the larger of $|u|_\infty$ at the start and $|v_0|_\infty$. Thus a finite initial segment is followed by a period. Take a common starting point and a common period for the $d-1$ differences.

With the current digit position, taken cyclically after the initial segment, store one bit $\varepsilon_\gamma$ for each difference. Initially all bits are $1$. When the next digit of $j$ is $u$ and the corresponding digit of $\gamma$ is $c_\gamma$, the new bit is
$$\varepsilon'_\gamma=\begin{cases}1&u>c_\gamma\\ \varepsilon_\gamma&u=c_\gamma\\ 0&u<c_\gamma\end{cases}$$
It records $r_{k+1}(j)\ge r_{k+1}(\gamma)$ after the digit at position $k$. The higher digit decides unless it is a tie. Lengthen the initial segment so that each difference has shown a nonzero digit before the period starts. We then know at each position whether $r_{k+1}(\gamma)$ is positive. Give this edge the integral weight
$$d u-(p-1)\sum_{\gamma:\ r_{k+1}(\gamma)>0}\varepsilon'_\gamma$$
Here and in the update the differences are indexed by $b\ne i$. Advancing the position and choosing $u=0,\ldots,p-1$ gives all edges. Keep only the vertices reachable from the initial state.

{\samepage
\begin{theorem}\label{p:digitgraph}
Suppose the roots are distinct modulo $\mathbb Z$, all differences are rational and $v(t)=d/(p-1)$. The bounded solution space has dimension $d$ if and only if none of the $d$ graphs has a directed cycle of negative total weight. For each row the periodic part needs at most $2^{d-1}l$ vertices, where $l$ is its common digit period.
\end{theorem}
\par}

\begin{proof}
Follow the digits of a fixed $j$, including leading zeros at the end. Each bit eventually turns off since a nonintegral difference has infinitely many nonzero digits. The accumulated weight is precisely $(p-1)v(w_{ij})$ by Lemma~\ref{p:digitcost}. If all cycles have weight at least zero, erasing cycles gives a lower bound by the minimum weight of a simple path from the start. In the other direction, traverse a reachable negative cycle arbitrarily many times, then take zero digits forever. These extra edges have weight at most zero. Thus some row has weights of arbitrarily negative valuation. Apply Theorem~\ref{p:allrows}. The vertex count follows by counting the possible bits at each position.
\end{proof}

One special case of the graph has a simple description in terms of points on a circle. Suppose that $a_i-a_j$ belongs to $\frac1{p-1}\mathbb Z$ for all $i,j$. After subtracting a common root we can mark the $d$ classes in $\mathbb Q/\mathbb Z$ on a circle of circumference $1$.

{\samepage
\begin{corollary}
Suppose all root differences belong to $\frac1{p-1}\mathbb Z$ and the roots are distinct modulo $\mathbb Z$. At $v(t)=d/(p-1)$ we have full dimension if and only if the marked points are equally spaced. In particular full dimension requires $d$ to divide $p-1$.
\end{corollary}
\par}

\begin{proof}
For $d=1$ the result holds by Proposition~\ref{p:repeated}. For $d\ge2$ let $c/(p-1)$ be the shortest gap between consecutive points, with $1\le c<p-1$. Orient the choice of initial root so that the difference to the other endpoint is $-c/(p-1)$ modulo $\mathbb Z$. By shifting that root we can assume the difference is exactly $-c/(p-1)$. This number has constant digit $c$. Take
$$j=c(1+p+\ldots+p^{n-1})$$
The first $n$ comparisons with this difference are equalities, so the total cost in the initial row is at most $n(dc-(p-1))$. Full dimension implies $dc\ge p-1$. Since all $d$ gaps sum to $1$, every gap must be $1/d$. Conversely the complete grid gives full dimension by Theorem~\ref{p:grid}. A shift of a root preserves dimension in both directions, as required.
\end{proof}

For example, at $p=7$ and $d=3$ we can mark $0,1/3,2/3$ and obtain all $3$ independent solutions. Moving the middle point to $1/6$ destroys full dimension. In that case the proof gives a row with weights of absolute value at least $7^{n/2}$ at the indicated indices. The obstruction uses the shortest gap alone.

The restriction on denominators cannot be removed. For example, take $p=2$ and the $3$ points $0,1/7,3/7$. Multiplying a gap by $7$ gives an integer, and the digits of the gaps repeat with period $3$ after a possible initial segment. The finite graph test gives the following list for the family $0,i/7,j/7$ with $0<i<j<7$. In the second column we give exactly the pairs with full dimension.
$$\begin{array}{|c|c|}\hline
p&(i,j)\\ \hline
2&(1,3),(1,5),(2,3),(2,6),(4,5),(4,6)\\ \hline
3&\emptyset\\ \hline
5&\emptyset\\ \hline
\end{array}$$
These finite results are obtained by \texttt{rootdigits.py}. In each graph start all vertex values at zero and at each round replace a value by the minimum of itself and the incoming values plus the respective edge weights, using the previous round throughout. After $k$ rounds we have the minimum weights of paths of length at most $k$ with arbitrary starting point. With $n$ vertices, a strict change at round $n$ detects a negative cycle. Indeed without one every minimum is attained on a simple path. Conversely stabilization would give values whose successive differences are bounded above by the edge weights, ruling out a negative cycle by summation.

\section{Quadratic gaps}

The decision in Theorem~\ref{p:digitgraph} is unchanged by varying the unit in $t$, and requires no search limit on the index $j$. For $d=2$ one can do more, even for an irrational difference. Translate so that $P=x(x-a)$, with $a\in\mathbf Z_p-\mathbb Z$. By shifting the second root by an integer we may assume that $a$ is a unit. Put
$$a=\sum_{i\ge0} c_i p^i,\qquad S_n=\sum_{i=0}^{n-1}\big(2c_i-(p-1)\big),\qquad S_0=0$$
Thus the walk goes up for a digit above the middle and down for a digit below the middle. In particular for $p=2$ all its steps have size $1$.

{\samepage
\begin{theorem}\label{p:strip}
At $v(t)=2/(p-1)$ the equation $x(x-a)\mu=tT_*\mu$ on $\mathbf Z_p$ has dimension $2$ if and only if there are integers $m,n_0$ such that
$$m\le S_n\le m+2\qquad(n\ge n_0)$$
For odd $p$ this allows at most $2$ distinct eventual heights, and for $p=2$ at most $3$.
\end{theorem}
\par}

\begin{proof}
Start with the row issuing from zero. We claim it is bounded if and only if, from some position on, no interval of digits gives a drop of more than $2$. In other words, we want
$$S_r-S_l\ge-2\qquad(r>l\ge n_0)$$
To see this write $j=\sum u_i p^i$. Call position $i$ active if $r_{i+1}(j)\ge r_{i+1}(a)$. Since $a$ is a unit these are precisely the contributions to $E_a(j)$. Split the active positions into maximal consecutive intervals $[l,r)$. On such an interval each $u_i\ge c_i$, and when $l>0$ the first inequality is strict because the preceding comparison failed. Thus the cost of the interval is
$$\sum_{i=l}^{r-1}(2u_i-(p-1))\ge S_r-S_l+2\,\mathbf 1_{l>0}$$
All inactive digits cost $2u_i\ge0$. If the drop bound holds, intervals starting in the tail have cost at least zero. The initial segment has bounded length, and at most one interval meets both parts. Its part in the tail loses at most $2$. This gives the uniform lower bound on $(p-1)v(w_{ij})$ for the row in question.

Conversely, if there are drops of more than $2$ arbitrarily far out, choose as many disjoint such intervals as desired. Remove any initial steps of size at least zero from each of them. At its new start $l$ one has $c_l<p-1$. Put $u_l=c_l+1$, copy the remaining digits of $a$ on the interval and put $u_i=0$ everywhere else. Every selected interval is active throughout. Its cost is exactly $S_r-S_l+2<0$, and outside these intervals the cost is at most zero. The valuations are unbounded below, proving the claim.

The other row uses $-a$. Since $c_0\ne0$, its digits after the first are $p-1-c_i$. Thus the second condition forbids a rise of more than $2$ on any interval sufficiently far out. Together the $2$ conditions say exactly that the tail lies in the displayed interval. Theorem~\ref{p:allrows} finishes the proof. Adding an integer to a nonintegral $p$-adic number changes only finitely many digits, so the criterion is independent of the preliminary shift.
\end{proof}

At an odd prime write $h=(p-1)/2$. The description says that eventually all digits belong to $\{h-1,h,h+1\}$, and after deleting all occurrences of $h$ in this tail the other digits alternate. For $p=2$ the walk eventually stays in $3$ consecutive levels. Starting at the middle level it must return there every $2$ steps. Thus after a finite initial segment the binary digits come in pairs $01$ or $10$, in arbitrary order. These descriptions give uncountably many examples, including nonperiodic ones. For instance one can choose the pairs in the binary case by putting $10$ at square indices and $01$ elsewhere.

The case $p=5$ already distinguishes $2$ rational gaps. For $a=-1/3$ the digits repeat $3,1$ because $8/(1-25)=-1/3$. The heights alternate between $0$ and $2$. The equation has dimension $2$, although the $2$ classes do not form a complete grid modulo $\mathbb Z$. For $a=-1/4$ every digit is $1$. The heights tend to minus infinity. In this example we can also determine the remaining dimension.

One can now ask how large the set of gaps giving both solutions is. Integers do not work, by the shift argument. Nevertheless in any fixed ball, no matter how small, some gap works. We measure the size of this set in the metric $|x-y|$ on $\mathbf Z_p$. Recall that for the Hausdorff dimension one covers by sets of diameter at most $\varepsilon$ and sums the $s$th powers of the diameters. The dimension is the infimum of $s>0$ for which the infimum of these sums tends to zero as $\varepsilon$ tends to zero.

{\samepage
\begin{corollary}
For $v(t)=2/(p-1)$ let $E$ consist of the gaps $a\in\mathbf Z_p$ for which $x(x-a)\mu=tT_*\mu$ has dimension $2$. For every nonempty open ball $D\subset\mathbf Z_p$ one has
$$
\dim_H(E\cap D)=
\begin{cases}
\displaystyle\frac{\log 2}{\log p}&p>2\\[4pt]
\displaystyle\frac{1}{2}&p=2
\end{cases}
$$
In particular $E$ is dense and has real Haar measure zero.
\end{corollary}
\par}

\begin{proof}
A ball of radius $p^{-n}$ with the boundary included is a prescription of the first $n$ digits. For odd $p$, first fix a finite initial segment and an interval of $2$ successive even heights. From either height there are precisely $2$ choices for the next digit. We can stay where we are by taking the middle digit, or move to the other height by taking one of its neighbors. Theorem~\ref{p:strip} covers $E$ by countably many sets of this type. For $p=2$ use pairs of digits after the initial segment, as above, with again $2$ choices. Write $l=1$ in the first case and $l=2$ in the second.

For a fixed prefix of length $n_0$, the cost of the cover obtained by taking $k$ further choices is
$$2^k p^{-(n_0+kl)s}$$
This tends to zero for $s>\log 2/(l\log p)$. To pass to the countable union, require the cost for the $j$th set to be below $2^{-j}\delta$ with any prescribed common upper bound on the diameters. At $s=1$ the same covers give Haar measure zero since a ball has measure equal to its diameter.

Conversely, inside $D$ choose any sufficiently long prefix. For odd $p$ use the present height and the one $2$ units above it. For $p=2$ start using the pairs immediately. The resulting digits cannot be eventually $0$ or eventually $p-1$, since either would force unbounded heights. Thus all the resulting gaps are in $E\cap D$. Make the choices independently with equal real probabilities. A ball of radius $p^{-n}$ with $n\ge n_0$ has probability at most
$$2^{-[(n-n_0)/l]}\le 2p^{n_0 s}p^{-ns},\qquad s=\frac{\log 2}{l\log p}$$
Any subset of positive diameter is contained in a closed ball of that diameter, and singletons have probability zero. Summing the probability bound over a cover proves the lower bound on dimension.
\end{proof}

There is also a simple obstruction for larger root sets. Take $d\ge2$ and let $a_b-a_i=\gamma$ be a difference between distinct integer orbits. Suppose its digit expansion contains strings of zeros of length greater than $d/(p-1)$ arbitrarily far out. To see the effect on the row from $a_i$, choose $k$ disjoint such strings, all after the first nonzero digit. Make $j$ by putting a single $1$ at the start of each string and zeros elsewhere. Then $s_p(j)=k$. On the whole of each selected string we have $0<r_l(\gamma)\le r_l(j)$, with $l$ the number of digits read. Hence at the critical valuation
$$(p-1)v(w_{ij})\le dk-(p-1)\sum_{i'=1}^k l_{i'}$$
where $l_{i'}$ are the lengths of the strings. This is at most $-k$. The other roots can only decrease the valuation in Lemma~\ref{p:digitcost}. By Theorem~\ref{p:allrows} full dimension is impossible.

In particular, for independent uniformly distributed roots in $\mathbf Z_p$, full dimension at the critical valuation has probability zero for every $d\ge2$. Indeed the first difference is Haar distributed and the probability of missing a specified zero string of length $l$ in $n$ disjoint blocks of that length is $(1-p^{-l})^n$. The countably many ordinary integer differences have probability zero as well. This argument uses a single difference and does not require independence among the different gaps.

We give a criterion for obtaining a single solution when full dimension fails. The argument works at the critical valuation even if the series of atoms does not converge in norm. Write $w_j$ for the row from zero for $P=x(x-a)$.

{\samepage
\begin{proposition}\label{p:onerow}
Suppose full dimension fails, the row $w_j$ is bounded, and for some $k_0\ge0$ we have
$$\sup_{j>0,\ p^{k_0}\mid j}|w_j|<1$$
Then the bounded solution space is one dimensional. It has a unique element giving the ball $p^{k_0}\mathbf Z_p$ mass $1$.
\end{proposition}
\par}

\begin{proof}
Take $N=p^k$ and put $\rho_N=\sum_{j=0}^{N-1}w_j\delta_j$. These measures are uniformly bounded. On the specified ball their masses have absolute value $1$, by the strict bound and $w_0=1$. Divide each measure by this mass to get $\nu_N$. The defect before dividing is
$$P\rho_N-tT_*\rho_N=-t w_{N-1}\delta_N=-P(N)w_N\delta_N$$
It tends to zero in norm since $P(0)=0$ and $w_N$ stays bounded.

We explain why convergence follows without extracting a compact subsequence. If the values on some continuous function are not Cauchy, take pairs of indices tending to infinity with the differences on that function bounded away from zero. Uniform boundedness and polynomial approximation allow us to replace the function by a fixed polynomial $f$. Write $g$ for the indicator of the specified ball. The $2$ rows of values on $g,f$ at each pair give a matrix whose determinant stays bounded away from zero, because both values on $g$ are $1$. Replace $g$ by a sufficiently close fixed polynomial $q$. The matrices still have uniformly bounded inverses.

Taking bounded linear combinations of the $2$ measures in each pair now produces sequences with respective values $(1,0)$ and $(0,1)$ on $q,f$, still with defects tending to zero. For any polynomial $u$, repeated use of the recursion reduces $u$ to a linear polynomial modulo terms $P v-t v(x+1)$. On any of our bounded sequences the latter terms have integrals tending to zero. The linear remainders for $q,f$ must be independent, since otherwise the prescribed values are impossible. They form a basis, so both sequences converge on every polynomial. By density they converge on every continuous function. Their limits are independent bounded solutions, contradicting the hypothesis.

Thus $\nu_N$ converges on every continuous function. The limit solves the equation and gives the prescribed ball mass $1$. Failure of full dimension now gives both conclusions.
\end{proof}

Here is a digit condition making the proposition particularly easy to use. Orient the gap so that the walk $S_n$ goes arbitrarily high, and suppose that after some index every drop is strictly less than $2$. The row from zero is bounded by the first part of the proof of Theorem~\ref{p:strip}, and the other row is unbounded at the critical valuation. For $j>0$ divisible by a sufficiently high power of $p$, its initial digits are zero. Since $a$ is a unit, all active intervals start in the tail with a strict first comparison. Each costs at least $1$, and if there are none the cost is $2s_p(j)>0$. Thus Proposition~\ref{p:onerow} applies. At $p=5$ change the gap $-1/4$ to $1/4$ by interchanging the roots and translating. All digits after the first are $3$, and we obtain the asserted dimension $1$.

The same calculation shows why the approximation condition in Theorem~\ref{p:cluster} cannot simply be dropped above the threshold. In fact one polynomial works for all nonzero parameters at or above the threshold.

{\samepage
\begin{theorem}\label{p:sparse}
For any prime $p$ put $m_1=2$, $m_{i+1}=p^{2m_i}$ and
$$\gamma=1+\sum_{i\ge1}p^{m_i}$$
For $P=x(x-\gamma)$ the space of bounded solutions on $\mathbf Z_p$ has dimension $1$ at every $t\ne0$ with $v(t)\ge 2/(p-1)$. The roots lie on distinct integer orbits.
\end{theorem}
\par}

\begin{proof}
The digits of $\gamma$ contain infinitely many ones and arbitrarily long strings of zeros, so $\gamma$ is not an ordinary integer. Take $j_i=1+\sum_{l=1}^i p^{m_l}$. In the row from zero the denominator includes $j_i-\gamma$ of valuation $m_{i+1}$. All other factors are integral. Thus
$$v(w_{0,j_i})\le j_i v(t)-m_{i+1}\to-\infty$$
Here the index $0$ denotes the root zero. The limit follows from $j_i<2p^{m_i}$. This excludes full dimension at every fixed $t\ne0$.

Translate the other root to zero, so the gap is $-\gamma$. After the units digit all its digits are $p-1$ except for $p-2$ at the isolated positions $m_i$. For odd $p$ all steps of its walk are at least zero. For $p=2$ the steps are $1$ with isolated steps $-1$, giving a drop of at most $1$ on every interval. Thus at equality the row from this root is bounded and satisfies the strict bound on multiples of a power of $p$. Increasing $v(t)$ only decreases the absolute values of its positive-index weights. Proposition~\ref{p:onerow} applies throughout.
\end{proof}

Thus $\gamma$ is a $p$-adic Liouville number. In fact
$$\frac{v(\gamma-j_i)}{j_i}=\frac{m_{i+1}}{j_i}>\frac{p^{m_i}}{2}$$
Consequently $v(w_{0,j_i})/j_i\to-\infty$. The Frobenius series of exponent zero has radius zero for every $t\ne0$, even when a bounded solution exists on the disc about $1$.

The grid construction now gives higher degree examples where exactly half the dimensions survive. Take the polynomial with roots $\gamma/m+j/m$ and $j/m$ for $0\le j<m$, where $p\nmid m$. The $2m$ integer orbits are distinct. Theorem~\ref{p:grid} and Theorem~\ref{p:sparse} give dimension $m$ at and above $2m/(p-1)$, since each transformed parameter has valuation $v(t)/m$.

The program \texttt{rootdigits.py} compares the digit formula with direct products and the finite graph with the quadratic criterion. For arbitrary roots Theorem~\ref{p:minor} still gives a dimension test.

\section{Transfer matrices}

How much of the solution space survives when the dimension is less than $d$? We compute it using matrices with one row per integer orbit, irrespective of the depth.

The idea is to mark the roots on the circle of residues modulo $p^k$. From one mark up to the next, translation determines the successive weights from a single initial value. Normalize each such segment by its largest weight. Passing from level $k+1$ to level $k$ now requires just one matrix. Its entries add the contributions above a given mark, so cancellation between leading units matters. We reduce these matrices modulo the maximal ideal and take the rank of their product, retaining at the finest level only the segments with sufficiently small final weight.

Translate one root to zero and use the shifts in Theorem~\ref{p:cluster}. Write
$$P(x)=\prod_{i=1}^e(x-a_i)^{m_i},\qquad a_i\in\mathbf Z_p,\qquad \sum_i m_i=d$$
where the $a_i$ are distinct modulo $\mathbb Z$. Fix $t\ne0$. Choose $b\ge1$ with $b v(t)$ integral and choose $\pi^b=p$. Let $\zeta$ be the Teichm\"uller lift of the residue of $t/\pi^{bv(t)}$. Multiplying a solution by $u^x$ replaces $t$ by $ut$ for $|1-u|<1$, by the binomial series. We can thus take $t=\pi^{bv(t)}\zeta$. Work in the finite extension $K=\mathbb Q_p(\zeta,\pi)$ with uniformizer $\pi$ and valuation $v_\pi=bv$. This gives the same dimension over $K$ as over $C$. Indeed Theorem~\ref{p:minor} and its proof apply over either field with exactly the same minors. Write a bar for reduction to the residue field of $K$.

At level $k$ put $q=p^k$, $r_i=r_k(a_i)$ and $B_{i,k}=a_i+q\mathbf Z_p$. Start at a level where all marks $r_i$ are distinct. Traverse the residues modulo $q$ in increasing cyclic order. The segment beginning at $r_i$ has length $l_{i,k}$, ending just before the next mark, with length $q$ for a single mark. Put
$$w_i(j)=\frac{t^j}{\prod_{s=1}^jP(a_i+s)},\qquad D_{i,k}=\max_{0\le j<l_{i,k}}\{-v_\pi(w_i(j))\}$$
A fine segment beginning at $r'_h=r_{k+1}(a_h)$ projects onto a concatenation of whole coarse segments, possibly with repetitions. For each $i,h$ sum over the occurrences of $i$ in this projection, namely
$$0\le j<l_{h,k+1},\qquad r'_h+j=r_i\ (q)$$
These occurrences determine the transfer matrix
$$A_k(i,h)=\sum_j\pi^{D_{h,k+1}-D_{i,k}}w_h(j)$$
from level $k+1$ to level $k$. At the final level $n$ we use the diagonal projection with entries
$$E_n(i,i)={\bf1}_{\{|t\pi^{D_{i,n}}w_i(l_{i,n}-1)|\le p^{-n/2}\}}$$
where the inequality tests the last ball of the segment beginning at mark $i$. This restriction on the columns requires no bound on rational approximation.

{\samepage
\begin{theorem}\label{p:segment}
The summands of $A_k$ are integral. For all sufficiently large $k$, then for all sufficiently large $n$ depending on $k$, the dimension of bounded solutions on $\mathbf Z_p$ equals
$$\operatorname{rank}(\overline A_k\overline A_{k+1}\ldots\overline A_{n-1}\overline E_n)$$
where the bars denote reduction modulo the maximal ideal.
\end{theorem}
\par}

\begin{proof}
On the ball $B_{i,k}$ the function $W_j(x)=t^j/\prod_{s=1}^jP(x+s)$ has $W_j(x)/w_i(j)$ in $1+p\mathbf Z_p$ for $0\le j<l_{i,k}$. Indeed no factor in the denominator at the center has valuation reaching $k$. The measure on the ball $j$ steps ahead is the translate of $W_j$ times the starting restriction, by successive division away from the marks. The norm on this segment is therefore $|\pi|^{-D_{i,k}}$ times the norm of the starting restriction. The same comparison along each projected segment gives
$$D_{h,k+1}=\max_{i,j}\{D_{i,k}-v_\pi(w_h(j))\}$$
over all occurrences in that column. This proves integrality term by term.

For a solution of norm at most one the vectors $x_k(i)=\pi^{-D_{i,k}}\mu(B_{i,k})$ are integral. The ball mass $j$ steps along the segment reduces to $\overline{\pi^{D_{i,k}}w_i(j)}\,\overline{x_k(i)}$. The relative error estimate for $W_j$ applies to the whole restriction, even if its mass is small by cancellation. Splitting a coarse starting ball into fine balls and using the same estimate after division by $\pi^{D_{i,k}}$ gives $\overline x_k=\overline A_k\overline x_{k+1}$. At level $n$, the norm of $P\mu$ on the next mark is at most $p^{-n}$. The equation and the norm at the last ball of the preceding segment give
$$|t\pi^{D_{i,n}}w_i(l_{i,n}-1)|\,|x_n(i)|\le p^{-n}$$
Thus $\overline E_n\overline x_n=\overline x_n$.

The unit ball of the finite dimensional solution space over $K$ is a full lattice. Its reduction injects into the collection of reduced masses of all balls, since the measure norm is their supremum in absolute value before reduction. Finitely many balls suffice by finite dimension, and they can all be refined to any sufficiently deep common level $k$. Their reductions factor through $\overline x_k$. This proves that the displayed rank is at least the dimension.

Conversely fix $k$ and suppose a minor of size $s$ is nonzero for infinitely many $n$. Pass to fixed row and column sets. For each selected column $h$ at level $n$ take the measure of norm one
$$\pi^{D_{h,n}}\sum_{0\le j<l_{h,n}} w_h(j)\delta_{a_h+j}$$
The first atom is at a root. All terms in the equation cancel except the final translate, of norm at most $p^{-n/2}$ by the column restriction. Both endpoints, including the first omitted point, project to marks at every coarser level. The equation is thus exact away from those marks, so the segment estimates and transfer identities down to level $k$ still hold. The normalized masses at level $n$ form the selected coordinate vectors. At level $k$ the chosen minor is a unit.

Compactness of the integer ring of $K$ gives a common subsequence converging on the countable family of residue balls. The uniform norm bound and density of locally constant functions give convergence on all continuous tests. The limiting measures solve the equation and retain a unit minor at the fixed level $k$, so they are independent. This proves the reverse bound for all sufficiently large $n$.
\end{proof}

{\samepage
\begin{theorem}\label{p:periodic}
Suppose all root differences are rational and $v(t)=d/(p-1)$. Take $b=p-1$. Then $E_n$ is eventually the identity and the matrices $\overline A_k$ are effectively ultimately periodic, given the rational differences with multiplicities and the residue of $t/\pi^d$. If $U$ is the product in increasing order of the matrices in any one period of the periodic part, the dimension is $\operatorname{rank}(U^e)$.
\end{theorem}
\par}

\begin{proof}
Take the representatives in $(-1,0]$, with common positive denominator $B$ prime to $p$. The lengths at level $k$ are at least $c p^k$ for some effective $c>0$ and all large $k$. Indeed if a segment of length $l$ runs from $a_i$ to the mark of $a_s$, then $B(a_i+l-a_s)$ is a positive multiple of $p^k$.

Set $q=p^k$ and $m=k-C_0$ for a sufficiently large fixed integer $C_0$. Then $p^m<l$. For $1\le u<p^m$ the valuations of $a_i+l-u-a_j$ equal those of $a_s-u-a_j$, since the latter are at most $m+O(1)<k$ by clearing denominators. For $j=s$ their sum is
$$v((p^m-1)!)=\frac{p^m-1}{p-1}-m$$
For every other $j$ the sum is at most $(p^m-1)/(p-1)+O(1)$. Indeed through level $m$ count at most $p^{m-v}$ occurrences at level $v$, and above that at most one per level. Hence
$$v(w_i(l-1))-v(w_i(l-p^m))\ge m_s m-O(1)$$
By normalization this gives the asserted column condition at level $k$ for all large $k$.

To compute the exponents of the transfer summands use the integer function
$$H_k(x)=d x-(p-1)\sum_{u=1}^x\sum_i m_i\min(k,v(u-a_i))\qquad(x\ge0)$$
Each full block contributes $H_k(x+q)-H_k(x)=d$. For an occurrence write $j=r_i-r_h+c' q$. The path from $a_h$ to $a_h+j$ after its initial point avoids marks of level $k+1$, so every valuation in the product is at most $k$. Truncation thus gives
$$v_\pi(w_h(j))=H_k(r_i)-H_k(r_h)+c'd$$
With $r'_h=r_h+q f_h$ put
$$G_h=H_{k+1}(r'_h)-H_k(r_h)=df_h-(p-1)\sum_{0<r'_i\le r'_h}m_i$$
Consequently $Z_{i,k}=D_{i,k}-H_k(r_i)$ satisfies
$$Z_{h,k+1}=\max_{i,c'}(Z_{i,k}-c'd)-G_h$$
The exponent of a summand is $Z_{h,k+1}-Z_{i,k}+G_h+c'd$. We only need differences within the vector, so subtract its maximum after each step, using the unnormalized new vector for that step's exponents.

The digits $f_h$ are ultimately periodic. The order of the marks is updated by sorting first on the new digit and then on the old order. These orders and digits determine the occurrences and the bounded integers $c'$ by traversing the $p$ copies of the coarse circle. Thus the driving data are effectively ultimately periodic. Choose a fixed $L$ with $cp^L>2$. Every segment $L$ levels later covers each coarse type. In the $L$ successive maxima each output therefore depends on every input by at least one path, and all path costs are bounded by the same constant in absolute value. The spread of the output is at most twice this constant. The normalized integer vector and the driving state eventually repeat. One can initialize at the first separated level by direct products and iterate to repetition.

For a fixed entry $(i,h)$, distinct occurrences give distinct integers $c'$. Their exponents differ by nonzero multiples of $d$. Since all exponents are at least $0$, at most one term survives reduction in that entry. We still need the units. Different paths contributing to a product of the reduced matrices can cancel. Write
$$j=r_k(a_i-a_h)+u q,\qquad u=c'-{\bf1}_{\{r_i<r_h\}},\qquad 0\le u<p$$
The factor $\overline\zeta^j$ is ultimately periodic, by computing the rational digit prefixes and $p^k$ modulo the order of $\overline\zeta$. For each $\gamma=a_s-a_h$ let $V(\gamma,j)$ be the reduction of the product of $n-\gamma$ for $1\le n\le j$ after stripping all powers of $p$. Let $c_0\in\{1,\ldots,p\}$ represent $\gamma$ modulo $p$. For $j=pa+r$ with $0\le r<p$ we have
$$V(\gamma,j)=(-1)^a\prod_{\substack{1\le n\le r\\n\ne c_0}}(\overline n-\overline\gamma)\ V\left(1+\frac{\gamma-c_0}{p},a+{\bf1}_{\{r\ge c_0\}}\right)$$
In each complete block the nonzero residues multiply to $-1$. Dividing the omitted progression by $p$ gives the last factor. All new gaps have denominator dividing $B$ and bounded ordinary absolute value by contraction, hence belong to a finite set.

For clarity, read the $k$ low digits of $a_i-a_h$ from the right, starting with the units digit, then append $u$. At each step the current length is the unread integer plus a carry of zero or one. Adding the carry to the next digit gives the remainder and a possible carry to the quotient. This carry and the indicator in the formula cannot both be one, because an overflow gives remainder zero. For odd $p$, track the parity of the current length, since the parity of $a$ is that of the length minus $r$. Run both initial parities and select the correct one from the digit sum including $u$. At $2$ the sign disappears. After the last digit a remaining length one is evaluated directly. All products encountered on the selected branch are nonzero before stripping. The accumulated residue and these finite states on an ultimately periodic digit stream give an effectively ultimately periodic output. The occurrence data specify the last digit $u$ periodically. Taking the indicated powers and inverses, and summing the terms of exponent zero, proves periodicity of the reduced matrices.

Start Theorem~\ref{p:segment} arbitrarily late in a chosen phase and end after whole periods. Powers of an $e$ by $e$ matrix have stable rank from the $e$-th power on. This gives the formula, independently of the starting phase.
\end{proof}

The program \texttt{segments.py} compares the exponents and units with direct products and the matrix products with direct projection of whole segments. The finite decision concerns rational differences. For arbitrary differences Theorem~\ref{p:segment} gives an eventual rank without a general stopping bound.

Can changing a unit change the dimension? At $p=3$ take
$$P(x)=x(x+1/13),\qquad t=3z,\qquad z\in\{1,-1\}$$
and order the roots as $0,-1/13$. We are at the critical valuation in both cases.

{\samepage
\begin{proposition}\label{p:unitexample}
For this polynomial the space of bounded solutions on $\mathbf Z_3$ has dimension $1$ at $t=3$ and dimension $0$ at $t=-3$.
\end{proposition}
\par}

\begin{proof}
Let $k=3a\ge3$, $q=3^k$ and $r=(q-1)/13$. At levels $k,k+1,k+2,k+3$ the second mark is $r,2q+r,2q+r,2q+r$, respectively, by reduction of $-1/13$. The minima of $H_3$ on the $2$ segments at level $3$ are $0,-2$. Applying the recursion of Theorem~\ref{p:periodic} gives
$$(0,2)\to(2,0)\to(2,2)\to(2,4)$$
for $Z$, up to a common additive constant in each vector. The differences therefore repeat every $3$ levels. Retaining the terms of exponent zero gives
$$\overline A_k=\begin{pmatrix}0&0\\1&1\end{pmatrix},\qquad \overline A_{k+1}=\begin{pmatrix}1&z\\0&1\end{pmatrix},\qquad \overline A_{k+2}=I_2$$
over $\mathbb F_3$. Indeed the surviving off-diagonal paths have lengths $j=r$ and $j=q-r$. The denominator at step $s$ is $s(s-j+\delta)$, with $\delta=q/13$ and $12q/13$, respectively. For $1\le s<j$ the unit of $s-j+\delta$ reduces to that of $s-j$. At $s=j$ the unit of $\delta$ reduces to $1$. Thus the stripped product reduces to $(-1)^{j-1}j$ times the square of a unit. This is $1$ in both cases, since $r$ is even with residue $-1$ and $q-r$ is odd with residue $1$. The remaining numerator is $z^j$.

The product over the period has zero first row and second row $(1,1+z)$. Its square is $1+z$ times the product. The stable ranks are therefore $1$ and $0$, as claimed.
\end{proof}

The program \texttt{units.py} computes the matrices from the individual denominator factors for both unit residues.

We can see the effect of this cancellation directly in the minors of Theorem~\ref{p:minor}. For $a=-1/13$ the program \texttt{minors.py} gives
$$\begin{array}{|c|c|c|c|}\hline
(\log_3 s_1,\log_3 s_2)&N=3^6&N=3^7&N=3^9\\ \hline
t=3&(2,0)&(2,0)&(3,0)\\
t=-3&(1,0)&(1,1)&(1,1)\\ \hline
\end{array}$$
Among the powers tested, the second size for $-3$ first exceeds $1$ at level $7$. This delay illustrates the difficulty of reading an eventual dimension from a finite calculation.

\section{Finite order and differential equations}

Let $E\subset C$ be nonempty and compact and let $h\ge0$ be an integer. For a polynomial $f$ and points $x_i\in E$ write $[x_0,\ldots,x_j]f$ for the divided difference, continued to coincident arguments by the polynomial formula. On the full diagonal this is $f^{(j)}(x_0)/j!$. A functional on $C[x]$ has order at most $h$ on $E$ if
$$|\Lambda(f)|\le K\|f\|_{E,h},\qquad \|f\|_{E,h}=\max_{0\le j\le h}\sup_{x_i\in E} |[x_0,\ldots,x_j]f|$$
for some constant $K$. It extends to the completion modulo the null space. At $h=0$ this is precisely a bounded measure. The definition for $h>0$ controls divided differences across distinct points, which is stronger information about test functions than a bound on their ordinary derivatives alone. See \cite{AS} for the general approximation theory.

We need $2$ elementary estimates. On a closed ball of radius $r$ about $a$ write $|f|_{a,r}=\max_i |f_i|r^i$ for the Gauss norm of $f=\sum_i f_i(x-a)^i$. A function polynomial on each ball of a finite partition of $E$ by relative closed balls of a common radius $0<r\le 1$ has well-defined divided differences, using the prescribed polynomial germs at repeated arguments. If the local Gauss norms are bounded by $M$, then
$$\|f\|_{E,h}\le M r^{-h}$$
On a single ball the divided difference of $(x-a)^i$ of order $j$ is zero for $i<j$ and otherwise the complete homogeneous symmetric polynomial of degree $i-j$ in the shifted nodes, by the recursion. For nodes in several balls, put $2$ nodes from different balls first and last. The recursion divides a difference of order $j-1$ values by a number of absolute value greater than $r$. Induction proves the bound.

{\samepage
\begin{lemma}\label{p:cutoff}
For any clopen $B\subset E$, polynomial $f$, and operator $D=\sum_{i=0}^d b_i(x)(d/dx)^i$ with polynomial coefficients, the pair $(1_B f,1_B Df)$ is a limit of $(f_n,Df_n)$ in the $2$ order-$h$ seminorms.
\end{lemma}
\par}

\begin{proof}
Choose a polynomial $R$ approximating $1_B$ uniformly with error strictly less than one, using Section~\ref{p:poisson}. On a sufficiently fine fixed equal-radius partition respecting $B$, all local Gauss norms of $R-1_B$ are bounded by some $\rho<1$. Indeed the Taylor coefficients of the positive-degree terms of $R$ are uniformly bounded as the centers range over $E$. As in \cite{GL}, take $f_n=R^{p^n}f$. The binomial estimate of Section~\ref{p:poisson} holds for the Gauss norm, so these polynomials converge in every local Gauss norm to $1_B f$. Differentiation costs at most $r^{-1}$ at this fixed radius, and polynomial multiplication is bounded. Apply the local Gauss estimate to both differences.
\end{proof}

For $m_n=\Lambda(x^n)$ write
$$M(z)=\sum_{n\ge0}m_nz^n,\qquad G(z)=\sum_{n\ge0}m_nz^{-n-1}$$
for the ordinary moment series and the Cauchy transform. A formal series is D-finite when it satisfies a nonzero homogeneous linear differential equation with polynomial coefficients~\cite{Stanley}. The leading coefficient of such an equation for $G$ singles out the points where derivatives can survive.

{\samepage
\begin{theorem}\label{p:finitejets}
Let $\Lambda$ have order at most $h$ on a compact nonempty $E\subset C$. The series $\sum_{n\ge0}\Lambda(x^n)z^n$ is D-finite exactly when $\Lambda$ is a finite linear combination of derivative evaluations of orders at most $h$ on $E$. In that case its Cauchy transform is rational with poles of order at most $h+1$. Every pole is a zero of the leading coefficient of any nontrivial homogeneous linear differential equation with polynomial coefficients satisfied by this transform.
\end{theorem}
\par}

\begin{proof}
The chain rule transfers this property between $G(z)$ and the ordinary series $z^{-1}G(z^{-1})$. Suppose $\sum_{j=0}^d A_j(z)G^{(j)}(z)=0$, with $A_d\ne0$. Multiplying by a polynomial $f(z)$ and extracting the coefficient of $z^{-1}$ gives, by formal integration by parts,
$$\Lambda(Df)=0,\qquad Df=\sum_{j=0}^d(-1)^j(A_jf)^{(j)}$$
Write $D=\sum_{i=0}^d b_i(x)(d/dx)^i$ with $b_d=(-1)^d A_d$. Lemma~\ref{p:cutoff} yields $\Lambda(1_B Df)=0$ for all clopen $B$.

Put $S=E\cap Z(A_d)$. Fix a clopen $U\subset E$ disjoint from $S$ and a polynomial $g$. At each $a\in U$ construct a polynomial $f_a$ of degree at most $h+d$ in $x-a$, with its first $d$ coefficients zero, such that
$$Df_a-g=0\ ((x-a)^{h+1})$$
For $0\le k\le h$ solve successively for the coefficient of degree $k+d$. Its multiplier in degree $k$ is $b_d(a)(k+d)!/k!\ne0$, and all lower coefficients are known. These coefficients depend continuously on $a$, hence are uniformly bounded on $U$. Thus $|Df_a-g|_{a,r}\le M r^{h+1}$ for $r\le1$, with a common $M$. At sufficiently small radius, partition $U$ into balls $B$ of radius $r$ and choose one center $a_B$ in each. By the local Gauss estimate and the localized identity,
$$|\Lambda(1_Ug)| =\left|\Lambda\left(\sum_{B\subset U}1_B(g-Df_{a_B})\right)\right| \le KMr$$
Taking $r\to0$ proves $\Lambda(1_Ug)=0$.

If $g$ has all derivatives through order $h$ zero on $S$, its local Gauss norms on small balls centered there are $O(r^{h+1})$. The complement contributes zero by the preceding argument. A final application of the local Gauss estimate gives $\Lambda(g)=0$. Thus $\Lambda$ factors through the finite list of derivatives at $S$ and is a linear combination of them. Conversely evaluation of the $j$-th derivative at $a$ has transform $j!/(z-a)^{j+1}$, giving all the remaining assertions.
\end{proof}

We return to the Poisson moments. The local Gauss estimate and Lemma~\ref{p:cutoff} permit the use of locally analytic test functions. On each ball of a fixed finite partition, a convergent power series in its normalized coordinate with coefficients tending to zero is a limit of polynomials in the local Gauss norm. Approximate each polynomial piece with the cutoff lemma and use the local Gauss estimate. Translation on an invariant compact set preserves the divided-difference norm. Multiplication by a fixed polynomial is bounded by the product rule for divided differences, obtained by induction from their recursion.

{\samepage
\begin{theorem}\label{p:jetpoisson}
Let $h\ge0$ be an integer. The moments $B_n(t)$ of $p_t$ have a realization of order at most $h$ on some compact subset of $C$ exactly when $v(t)\ge1/(p-1)$. This remains true after every invertible affine change of the moment variable.
\end{theorem}
\par}

\begin{proof}
Sufficiency follows from Theorem~\ref{p:poissonthreshold}. For necessity assume $t\ne0$. Enlarge the compact set to $Y=(E+\mathbf Z_p)\cup\mathbf Z_p$. The functional $\Lambda$ is still bounded in the order-$h$ norm, and $x\Lambda=tT_*\Lambda$ holds on polynomials by the Touchard identity, hence on the completion. We first show that $\Lambda$ vanishes locally outside $\mathbf Z_p$.

Fix $a\in Y-\mathbf Z_p$ and let $\Delta=\operatorname{dist}(a,\mathbf Z_p)>0$. Put $N=p^k$ for large $k$, $B=Y\cap\{|x-a|\le |N|\}$ and $z=(x-a)/N$. Translation by $N$ preserves $B$. Restricting the iterated relation to $B$ gives, for the functional $\nu(f)=\Lambda(1_B f(z))$ on the $1$-variable Tate algebra $C\langle z\rangle$,
$$T_*\nu=W\nu,\qquad W(z)=t^{-N}\prod_{j=0}^{N-1}(a-j+Nz)$$
Here $\nu$ is continuous in the Gauss norm by the local Gauss estimate. We give a local analytic change of weight. Write $w=W(0)$ and $\rho=|N|/\Delta$. The coefficient of $z^n$ in
$$\log(W(z)/w)=\sum_{j=0}^{N-1}\log(1+Nz/(a-j))$$
has absolute value at most $n\rho^n$ for $n\ge1$. The monomial $z^n$ admits a polynomial primitive $g_n$ for the backward difference $g_n(z)-g_n(z-1)$ of Gauss norm at most $n+1$. Indeed expand in falling factorials with integral Stirling coefficients and use $(z+1)_{j+1}/(j+1)$ as primitive of $(z)_j$. Thus a primitive $g$ of the logarithm has norm at most $\sup_{n\ge1} n(n+1)\rho^n$, tending to zero as $k$ grows. For large $k$ the exponential series gives an invertible $H=\exp(g)$ satisfying $H(z)/H(z-1)=W(z)/w$. The exponential converges for norm less than $p^{-1/(p-1)}$ by Legendre's formula, and the formal logarithm and exponential identities hold by convergence there.

Consequently $T_*(H\nu)=wH\nu$. The map $f(z)\to f(z+1)-wf(z)$ is surjective on polynomials, by triangularity for $w\ne1$ and discrete integration for $w=1$. Hence $H\nu$ vanishes on the dense polynomials and $\nu=0$. This holds for all sufficiently small such balls around $a$. Compactness and disjoint refinement show that any clopen part outside $\mathbf Z_p$ contributes zero on polynomial tests.

For $l\ge1$ retain only the union of the balls of radius $r=p^{-l}$ around $\mathbf Z_p$ in $Y$. On each ball the local Gauss norm of $(x)_n$ is at most $p^{-\sum_{j=1}^{l}[n/p^j]}$, by counting factors in the appropriate residue class at each level. Thus for some $K$ independent of $n,l$,
$$|t|^n=|\Lambda((x)_n)|\le K p^{hl-\sum_{j=1}^{l}[n/p^j]}$$
First take $n$ to infinity at fixed $l$, then let $l$ grow. This gives $v(t)\ge1/(p-1)$. The affine assertion follows since composition with $x\to a+bx$ multiplies a divided difference of order $j$ by $b^j$ on the transformed nodes.
\end{proof}

The backward difference primitives used in the proof are checked in \texttt{padic2\_check.py}.

How much regularity do we lose when several roots lie in $\mathbf Z_p$? The answer for finite order is simpler than for measures. The threshold for the whole space depends only on the degree, even for the Liouville examples.

{\samepage
\begin{theorem}\label{p:allorders}
Let $P(x)=\prod_{i=1}^d(x-a_i)$, with $d\ge1$ and $a_i\in\mathbf Z_p$, repetitions allowed. Consider the $d$-dimensional space of polynomial solutions of $P L=tT_* L$.
\begin{enumerate}
\item If $v(t)<d/(p-1)$, no nonzero solution has finite order on any compact subset of $C$.
\item If $v(t)\ge d/(p-1)$, every solution has order at most $d-1$ on $\mathbf Z_p$.
\end{enumerate}
\end{theorem}
\par}

\begin{proof}
List the roots, then the roots shifted by $1$, then those shifted by $2$, and so on. In formulas put $x_{kd+i}=k+a_{i+1}$ for $k\ge0$ and $0\le i<d$. The corresponding Newton polynomials are
$$G_{kd+r}(x)=\prod_{j=0}^{k-1}P(x-j)\cdot R_r(x-k),\qquad R_r(x)=\prod_{i=1}^r(x-a_i)$$
where $0\le r<d$. Thus $G_n(x)=\prod_{j<n}(x-x_j)$, and iteration gives $L(G_{kd+r})=t^k L(R_r)$.

Suppose first that $v(t)\ge d/(p-1)$. For $n=kd+r$ we claim that
$$|[x_0,\ldots,x_n]f|\le |k!|^{-d}\|f\|_{\mathbf Z_p,d-1}$$
As long as more than $d$ nodes remain, place a pair at maximum distance first and last and apply the divided difference recursion. No point occurs more than $d$ times, so the divisor is nonzero. Stop with at most $d$ nodes.

Fix $l\ge1$ and follow one branch of this recursion. At the first division by a difference of valuation at least $l$, all remaining nodes lie in one residue class modulo $p^l$. For each root the list uses at most the shifts $0,\ldots,k$. Hence that class contains at most $d(1+[k/p^l])$ nodes of the original list, with multiplicity. Each division removes one node, leaving $d$ at the end. There are at most $d[k/p^l]$ such divisions. Summing over $l$ bounds the total valuation of the divisors by $d v(k!)$, proving the claim by the ultrametric inequality.

In the Newton expansion of $f$ the coefficient of $G_n$ is precisely this divided difference, also for repeated nodes by polynomial continuation. Since $|t|^k\le |k!|^d$, we obtain
$$|L(f)|\le\max_{0\le r<d}|L(R_r)|\cdot\|f\|_{\mathbf Z_p,d-1}$$
In particular the bound is uniform as roots approach one another for fixed values on the $R_r$.

Conversely, let $L$ be nonzero of order at most $h$ on a compact $E$, with $t\ne0$. Use $Y=(E+\mathbf Z_p)\cup\mathbf Z_p$ as in Theorem~\ref{p:jetpoisson}. On a small ball about $a\in Y-\mathbf Z_p$ the iterated equation has weight
$$W(z)=t^{-N}\prod_{j=0}^{N-1}\prod_{i=1}^d(a-a_i-j+Nz)$$
All $a_i+j$ belong to $\mathbf Z_p$. Thus the coefficient of degree $n\ge1$ in $\log(W/W(0))$ is still bounded by $n(|N|/\operatorname{dist}(a,\mathbf Z_p))^n$ in absolute value. The same primitive and change of weight give vanishing on every clopen set disjoint from $\mathbf Z_p$.

Choose $r$ with $L(R_r)\ne0$, possible since the $R_r$ form a basis in degrees below $d$. For $k\ge1$ take $l=[\log_p k]$. Keep only the balls of radius $p^{-l}$ meeting $\mathbf Z_p$. On each, every product $\prod_{j<k}(x-a_i-j)$ has Gauss norm at most $|k!|$ by counting residues through level $l$, and $R_r(x-k)$ has norm at most $1$. Thus
$$|t|^k|L(R_r)|=|L(G_{kd+r})|\le K p^{lh}|k!|^d$$
Taking $k$th roots gives $v(t)\ge d/(p-1)$.
\end{proof}

For instance take $p=3$ and $P=x(x+1/13)$. Combining Proposition~\ref{p:unitexample} with Theorem~\ref{p:allorders} gives the dimensions
$$\begin{array}{|c|cc|}\hline
 &t=3&t=-3\\ \hline
\text{order at most }0&1&0\\
\text{order at most }1&2&2\\ \hline
\end{array}$$
Changing the sign destroys the last bounded measure. Both independent solutions survive at order $1$.

We compare this result with logarithmic growth in the sense of Dwork~\cite{Dg} and Chiarellotto and Tsuzuki~\cite{CT}. Say that $y(1+z)=\sum_{n\ge0}b_n z^n$ has logarithmic growth at most $\alpha\ge0$ if
$$|b_n|=O((n+1)^\alpha)$$
Equivalently the Gauss norm at radius $\rho$ is $O((\log(1/\rho))^{-\alpha})$ as $\rho$ increases to $1$. Indeed maximize $(n+1)^\alpha\rho^n$ in one direction and take $\rho=\exp(-1/(n+1))$ in the other, using real exponentials.

{\samepage
\begin{lemma}\label{p:amiceorder}
For an integer $h\ge0$, a linear form $L$ on $C[x]$ has order at most $h$ on $\mathbf Z_p$ exactly when its Amice transform has logarithmic growth at most $h$.
\end{lemma}
\par}

\begin{proof}
Write $\|f\|_h=\|f\|_{\mathbf Z_p,h}$. For $1\le q=p^l\le n<pq$ the Gauss norm of $\binom{x}{n}$ on each residue ball modulo $q$ is at most $1$, since $\sum_{j=1}^l[n/p^j]=v(n!)$. Thus $\|\binom{x}{n}\|_h\le q^h$, proving one implication.

Conversely let $\Delta f(x)=f(x+1)-f(x)$. The binomial expansion of a polynomial in the Mahler basis has coefficients $\Delta^n f(0)=n![0,1,\ldots,n]f$. For $n\ge h$ use the same recursion as in Theorem~\ref{p:allorders}, now stopping with $h+1$ nodes. In a class modulo $p^j$ we started with at most $1+[n/p^j]$ nodes. Thus there are at most $\max(0,[n/p^j]-h)$ divisions of valuation at least $j$ on any branch. Multiplication by $n!$ gives
$$|\Delta^n f(0)|\le p^{-\sum_{j\ge1}\min(h,[n/p^j])}\|f\|_h\le C_h(n+1)^{-h}\|f\|_h$$
For $h>0$ count the levels with $p^j\le n/h$. The case $h=0$ is immediate, and we can enlarge $C_h$ for $n<h$. Applying $L$ to the finite expansion proves the assertion.
\end{proof}

Thus at and above the threshold all formal solutions of $P(\theta)y=tuy$ at $1$ converge on the open unit disc about $1$ and have logarithmic growth at most $d-1$. The exponent agrees with Dwork's general bound for equations solvable on the disc. Here the Newton expansion gives convergence and the bound together. What are the intermediate dimensions?

{\samepage
\begin{theorem}\label{p:growth}
For $m\ge1$ and $v(t)\ge m/(p-1)$, the solutions of $\theta^m y=tuy$ on $|u-1|<1$ of logarithmic growth at most $\alpha\ge0$ form a space of dimension
$$\min(m,1+[\alpha])$$
In particular the growth filtration has one jump at each of $0,1,\ldots,m-1$.
\end{theorem}
\par}

\begin{proof}
By Proposition~\ref{p:amice} and Theorem~\ref{p:allorders} we have an $m$-dimensional space of functionals $L$ of order at most $m-1$. Put $q=p^l$, $l\ge0$, and examine the ball about zero in its own coordinate. Define
$$U_l(f)=L(1_{q\mathbf Z_p}(x) f(x/q)),\qquad c_l=(U_l(z^r))_{0\le r<m}$$
Here $c_l$ is a column and $U_l$ acts continuously on $C\langle z\rangle$ by the local Gauss estimate. All vector and matrix norms are maximum norms.

First we show that $\|U_l\|=\|c_l\|$. Iterating the translation equation $q$ times gives
$$U_l(z^m f(z))=U_l(A_q(z)f(z+1)),\qquad A_q(z)=\frac{t^q}{(q!)^m}\prod_{a=1}^{q-1}(1+qz/a)^{-m}$$
Indeed on $q\mathbf Z_p$ divide the test function by $q^m\prod_{a=1}^{q-1}(x-a)^m$ before translating by $q$. Each $|q/a|<1$ and $s_p(q)=1$, so $\|A_q\|\le\eta=p^{-m/(p-1)}<1$. Every monomial of degree at least $m$ therefore has image of absolute value at most $\eta\|U_l\|$. Taking the supremum over all monomials proves the equality.

For $0\le j<q$ the analogous iteration through $j$ steps gives
$$L(1_{j+q\mathbf Z_p}(x) f((x-j)/q))=U_l(W_j(qz)f(z)),\qquad W_j(X)=\frac{t^j}{\prod_{a=1}^j(X+a)^m}$$
For $j=0$ take $W_0=1$, and otherwise $\|W_j(qz)\|\le\eta$ by Legendre's formula. Hence $c_l=0$ implies vanishing on every residue ball, so $L=0$. By dimension each $c_l$ gives coordinates on the whole space.

We claim that logarithmic growth at most $\alpha$ is equivalent to $\|c_l\|=O(q^\alpha)$. In one direction take $q\le n<pq$ and apply the last formula to the binomial polynomial on each ball. Its local Gauss norm is at most $1$ by Lemma~\ref{p:amiceorder}. This gives $|L(\binom{x}{n})|\le\|c_l\|$.

Conversely take $g(x)=1_{q\mathbf Z_p}(x)(x/q)^r$ with $0\le r<m$ and write $Sg(x)=g(x+1)$. Then $(S^q-1)^{r+1}g=0$, since the indicator is invariant and each difference lowers the degree. Also $\Delta^q=S^q-1+pD$ with $D$ an integral polynomial in $S$. Expanding in blocks of length $q$ therefore gives
$$|\Delta^n g(0)|\le p^{-\max(0,[n/q]-r)}$$
Indeed only terms with at most $r$ copies of $S^q-1$ survive. This exponential decay for fixed $q$ gives convergence of the Mahler expansion in the order-$(m-1)$ norm by the binomial estimate. Its sum is $g$, since values determine divided differences on distinct nodes and these are dense in every list of nodes in $\mathbf Z_p$. We may apply $L$ termwise. Under the growth hypothesis we get
$$|U_l(z^r)|\le C_0\sup_{n\ge0}(n+1)^\alpha p^{-\max(0,[n/q]-r)}\le C_1 q^\alpha$$
The last bound follows by grouping the terms with the same $[n/q]$. This proves the claim for real $\alpha$.

It remains to pass between levels. Split $q\mathbf Z_p$ into its $p$ residue balls modulo $pq$. The restriction formula gives
$$c_l(r)=\sum_{i=0}^{p-1}U_{l+1}\left(W_{iq}(pqz)(i+pz)^r\right)$$
The term at $i=0$ is $p^r c_{l+1}(r)$. For $i>0$ every $a$ in the denominator has $v(a)\le l$. Hence the coefficient of $z^s$ inside $U_{l+1}$ has absolute value at most $\eta p^{-s}$, by expansion in $pz$. All terms of degrees $s\ge m$ together give a linear form of norm at most $\eta p^{-m}$ in $c_{l+1}$, since $\|U_{l+1}\|=\|c_{l+1}\|$. We conclude that
$$c_l=(1+E_l)\,{diag}(1,p,\ldots,p^{m-1})c_{l+1},\qquad \|E_l\|\le\eta<1$$
Both $1+E_l$ and its inverse preserve the norm and change a vector by strictly less than its norm when it is nonzero.

Take $h=[\alpha]<m-1$. Split each vector into its coordinates $0,\ldots,h$ and the remaining coordinates. If the second part strictly dominates at one level, this persists on passing to the next level. Indeed we first apply $(1+E_l)^{-1}$ and then multiply the coordinates by $p^{-r}$. The norm grows by a factor at least $p^{h+1}$ at each step. This excludes growth $O(q^\alpha)$. Projection onto the first $h+1$ coordinates at level zero is therefore injective on the required space.

Conversely fix a level $N$ and let $c_N$ range over the first $h+1$ coordinate directions. In descending from $N$ the first part keeps the full norm, and each step retains at least $p^{-h}$ times the preceding norm. Thus on a space of dimension $h+1$ we have
$$\|p^{lh}c_l\|\le\|c_0\|\qquad(0\le l\le N)$$
Stack the maps $c_0\to p^{lh}c_l$ through level $N$. The rows are nested as $N$ grows and include the identity. By the minimum formula in the proof of Theorem~\ref{p:minor}, at least $h+1$ of the sizes stay bounded by $1$. The isometric lifting argument there uses only these nested rows and gives $h+1$ independent vectors with a uniform bound through all levels. This proves the lower bound. For $\alpha\ge m-1$ the whole space qualifies by Lemma~\ref{p:amiceorder}.
\end{proof}

The same dimensions hold for $t\ne0$ when all roots lie on one integer orbit in $\mathbf Z_p$. The individual shifts in Theorem~\ref{p:cluster} and their inverses preserve each integral order by translation and polynomial multiplication. On Amice transforms these operations use multiplication by $u^{\pm1}$ and polynomials in $\theta$, which preserve each real growth bound as well. After moving all roots to one point, translation to zero multiplies the transform by a binomial series with bounded coefficients and bounded inverse.

\section{Joint moments and factorial ratios}
Write $\mathbb N_0=\{0,1,2,\ldots\}$. Let $E=\prod_{i=1}^r E_i$ be a product of nonempty compact subsets of $C$. For $h\ge0$ use the maximum of the absolute values of all mixed divided differences of multiorder $\alpha$ with $|\alpha|\le h$, using independent lists of nodes in $E_i$ for each variable, including repetitions. The operators in different variables commute. Let $\Lambda$ be bounded by a constant times this seminorm on polynomials. Write $\mathbf X^\alpha=\prod_i X_i^{\alpha_i}$. We use D-finiteness in the sense of Lipshitz \cite{Lip}, finite-dimensional span of all partial derivatives over the rational function field.

{\samepage
\begin{theorem}
The joint series $\sum_{\alpha\in\mathbb N_0^r}\Lambda(\mathbf X^\alpha)\mathbf z^\alpha$ is D-finite if and only if $\Lambda$ is a finite sum of evaluations of mixed derivatives of total order at most $h$ at points of $E$. In particular it is then rational. For a bounded measure on any compact subset of $C^r$, D-finiteness is equivalent to finite support.
\end{theorem}
\par}

\begin{proof}
Fix coordinate $i$, write its series variable as $z$ and denote the others by $\mathbf y$. Write the series as $\sum_\eta M_\eta(z)\mathbf y^\eta$. D-finiteness gives a nonzero polynomial-coefficient equation involving only derivatives in $z$. Write its operator as $\sum_\gamma\mathbf y^\gamma L_\gamma(z,\partial_z)$ and choose the least $\gamma=\beta$ with $L_\beta\ne0$ in graded lexicographic order. Taking the coefficient of $\mathbf y^{\eta+\beta}$ gives
$$L_\beta M_\eta=-\sum_{\gamma>\beta}L_\gamma M_{\eta+\beta-\gamma}$$
with terms of negative index $0$. Each contributing index on the right precedes $\eta$.

We prove inductively that all $M_\eta$ are rational, with possible finite poles confined to zeros of the leading coefficient of $L_\beta$. The right hand side is rational by induction. A rational function is killed by a nonzero polynomial-coefficient differential operator, so composition yields a homogeneous equation for $M_\eta$. The associated functional in $X_i$ is bounded in the $1$-variable order-$h$ norm, since it tests against a fixed monomial in the other variables. Theorem~\ref{p:finitejets} makes $M_\eta$ rational. At an additional finite pole the highest derivative in $L_\beta$ would have strictly largest pole order and the right hand side would be regular, a contradiction. This also works for an operator of order $0$.

Let $S_i\subset E_i$ consist of zero if present and the reciprocals in $E_i$ of nonzero roots of that leading coefficient. By Theorem~\ref{p:finitejets} all the slice functionals are supported as jets on $S_i$, since jets at a nonzero point give poles at its reciprocal and the highest nonzero jet cannot cancel there. Thus $\Lambda$ annihilates the ideal generated by the univariate polynomials $\prod_{a\in S_i}(X_i-a)^{h+1}$ for $1\le i\le r$. Univariate Hermite interpolation in each coordinate expresses $\Lambda$ by mixed derivatives on the finite grid $\prod_i S_i$ with each individual order at most $h$.

To see the total order bound, fix a grid point $a$ and a multiindex $\alpha$ in this last range. Cut off $(\mathbf X-a)^\alpha$ to the product of balls of radius $\delta\le1$ about $a$ small enough to isolate the grid point. These products of univariate cutoffs belong to the completion by Lemma~\ref{p:cutoff}, since mixed differences of products in distinct variables factor. In one variable the cutoff power of degree $\alpha_i$ has differences of order $j_i$ bounded by $\delta^{\alpha_i-j_i}$ by the local Gauss estimate applied with $h=j_i$. Thus the mixed seminorm is at most $\delta^{|\alpha|-h}$. The jet formula gives the coefficient of the chosen derivative times $\prod_i\alpha_i!$, independently of $\delta$. This forces that coefficient to vanish when $|\alpha|>h$. Conversely a mixed point derivative gives a product of rational series, proving sufficiency.

For a bounded measure on a compact subset, first extend by zero to the product of its coordinate projections. Polynomials are dense there by $1$-dimensional approximation of clopen rectangles and finite partitions. Hence the point-mass formula at $h=0$ holds on continuous functions and the masses outside the original compact set vanish.
\end{proof}

To pass from a joint array to the moments of a polynomial in the coordinates, we need control of divided differences after composition.

{\samepage
\begin{lemma}\label{p:push}
For this mixed divided-difference seminorm, pushforward under any polynomial $F:E\to C$ preserves the upper bound $h$ on order, with target compact set $F(E)$.
\end{lemma}
\par}

\begin{proof}
Use a grid of nodes $x_{i,0},\ldots,x_{i,\alpha_i}$ in each variable, and write $\Delta_{\beta,\gamma}$ for the mixed difference on the subgrid of indices $\beta_i,\ldots,\gamma_i$. Write $x_\beta$ for the grid point of multiindex $\beta$. The product rule is
$$\Delta_{0,\alpha}(fg)=\sum_{0\le\beta\le\alpha} (\Delta_{0,\beta}f)(\Delta_{\beta,\alpha}g)$$
Indeed apply the univariate rule successively, with repeated nodes allowed by polynomial continuation. Apply it formally to $(Z-F)(Z-F)^{-1}=1$ at infinity. For $|\alpha|>0$ this gives
$$\Delta_{0,\alpha}(Z-F)^{-1} =\frac{1}{Z-F(x_0)} \sum_{0<\beta\le\alpha}(\Delta_{0,\beta}F) \Delta_{\beta,\alpha}(Z-F)^{-1}$$
where $0<\beta$ means $\beta\ne0$ with each coordinate $\ge0$. Iteration gives products of at most $|\alpha|+1$ reciprocal linear factors with nodes in $F(E)$, weighted by products of at most $|\alpha|$ divided differences of $F$. The coefficients are uniformly bounded by compactness and fixed $h$. Multiply by a polynomial $g(Z)$ and extract $Z^{-1}$. On the left this gives $\Delta_{0,\alpha}g(F)$. Each reciprocal product on the right gives the corresponding univariate divided difference of $g$, by the complete homogeneous polynomial formula. This proves the required bound.
\end{proof}

The program \texttt{padic2\_check.py} checks the mixed resolvent identity on finite grids. In particular we may take the image under a monomial and read the resulting moments along a ray in the original array.

The first examples already occur for a single character.

The main character $\chi=\sum_i u_{ii}$ of $S_N^+$ for $N\ge4$ has the free Poisson law $\pi_1$. Its moments are the Catalan numbers $C_n$ by \cite{banica}. They are a special case of the Raney numbers studied by M{\l}otkowski \cite{Ml}.

{\samepage
\begin{corollary}
For integers $D\ge2$ and $l\ge1$, consider the Raney numbers
$$R_n(D,l)=\frac{l}{Dn+l}\binom{Dn+l}{n}$$
These include the Fuss-Catalan numbers $R_n(D,1)$, with $R_n(2,1)=C_n$. No affine image of $(R_n(D,l))_{n\ge0}$ with nonzero slope admits a finite-order realization on a compact subset of $C$. The same holds for the semicircle law $\gamma_1$ and for the main character of an infinite-dimensional standard easy Hopf algebra with self-dual generator and D-finite moment series as in \cite{GL}.
\end{corollary}
\par}

\begin{proof}
By Lagrange inversion the generating series is $F^l$, with $F=1+zF^D$ and $F(0)=1$. It is algebraic, hence D-finite. If $F^l$ were a rational function $R(z)$, it would be regular at zero. Substituting $z=(t-1)/t^D$ at $t=1$ gives $t^l=R((t-1)/t^D)$ by the defining equation and uniqueness. As an identity of rational functions this is impossible at infinity, since $D\ge2$. For $\gamma_1$, the law of $\chi$ for $O_N^+$ with $N\ge2$, the even moments are Catalan and the odd ones vanish. Its series is algebraic and nonrational, since extracting the even subsequence of a rational series again gives a rational series by the constant-coefficient recurrence. In the Hopf algebra case nonrationality follows directly from \cite{GL}. Apply Theorem~\ref{p:finitejets}. An invertible affine substitution preserves finite order on the transformed compact set, since the divided difference of order $j$ is multiplied by the $j$-th power of the slope under composition.
\end{proof}

For a hypergeometric tail we can test realizability directly from the quotient of successive terms. We use the shift structure of rational functions underlying the normal forms of Abramov and Petkov\v{s}ek \cite{AP}. For a rational function $H\ne0$ and each class modulo $\mathbb Z$ meeting its finite divisor, choose a representative $a$ and write $d_j=\operatorname{ord}_{a+j}H$ and $c_j=\sum_{i<j}d_i$.

{\samepage
\begin{theorem}\label{p:hyper}
Suppose $m_n$ is eventually nonzero with $m_{n+1}/m_n=H(n)$ for all sufficiently large $n$. A compact realization of finite order exists if and only if in every class
$$\sum_j d_j=0,\qquad c_j\ge0\quad(j\in\mathbb Z)$$
In that case put $P(X)=\prod_{a,j}(X-a-j)^{c_j}$, one representative per class. There are $\lambda,A\in C^\times$ such that $e_n=m_n-A\lambda^nP(n)$ is eventually zero. The least possible order is
$$\max\big(\deg P,\ \max\{n:e_n\ne0\}\big)$$
where the empty maximum is $-1$.
\end{theorem}
\par}

\begin{proof}
Writing $H=U/V$, $M=\sum m_n z^n$ and $\theta=z\,d/dz$, the recurrence gives a polynomial right hand side for $[V(\theta-1)-zU(\theta)]M$. The operator is nonzero by its action on monomials. Differentiating sufficiently many times gives a homogeneous equation. Thus $M$ is D-finite and a finite-order realization forces rationality by Theorem~\ref{p:finitejets}.

A rational series has a tail $\sum_\lambda P_\lambda(n)\lambda^n$ with distinct nonzero bases and nonzero polynomials, by partial fractions. Such bases are independent over polynomial coefficients. Indeed the forward shift minus $\lambda$ lowers degree on the $\lambda$-term and preserves degree on every other term. Applying sufficiently many factors to eliminate all terms but one proves independence. Substitution in the cleared recurrence now gives $H(X)=\lambda P_\lambda(X+1)/P_\lambda(X)$ for each base. Evaluating the limit at infinity leaves just one base. Writing $c'_j=\operatorname{ord}_{a+j}P_\lambda$ yields $d_j=c'_{j+1}-c'_j$, so $c_j=c'_j$ and the tests follow.

Conversely these tests give a finite polynomial $P$ as displayed, and $H(X)P(X)/P(X+1)$ has no finite zero or pole, hence is a nonzero constant $\lambda$. Comparing tails gives $A$. The functional
$$f\to A\big[P(x\,d/dx)f\big](\lambda)+ \sum_{e_n\ne0}\frac{e_n}{n!}f^{(n)}(0)$$
has the prescribed moments and order at most the stated maximum. No lower order is possible by the pole bound of Theorem~\ref{p:finitejets}, since the top derivatives at the distinct points $\lambda,0$ cannot cancel.
\end{proof}

For factorial ratios it suffices to find a single class where the divisor of the quotient has nonzero sum.

{\samepage
\begin{proposition}[Factorial ratios on every progression]\label{p:ratio}
Let $(e_j)_{j\ge1}$ be finitely supported integers, not all zero. Fix $b\ge1$, $0\le r<b$, $u\in C^\times$ and a nonzero rational function $R\in C(X)$ regular at every integer $n\ge0$. For each prime $p$, no finite-order functional on any compact subset of $C$ has moments
$$m_n=u^n R(n)\prod_{j\ge1}\big((j(bn+r))!\big)^{e_j}\qquad(n\ge0)$$
The same conclusion holds after any invertible affine change of the moment variable.
\end{proposition}
\par}

\begin{proof}
The eventual ratio is
$$H(X)=u\,\frac{R(X+1)}{R(X)} \prod_j\prod_{i=1}^{jb}(jbX+jr+i)^{e_j}$$
Take $J=\max\{j:e_j\ne0\}$. On the translate containing $-r/b-1/(Jb)$ the factor from $R$ contributes zero in total. Of the remaining factors only $(j,i)=(J,1)$ contributes, since the fractions $i/(jb)$ lie in $(0,1]$ and the smallest occurs uniquely. The sum is $e_J\ne0$, contradicting Theorem~\ref{p:hyper}. Apply affine invariance.
\end{proof}

This applies to the factorial data of \cite{digit} with arbitrary digit offsets. In particular, for every nonzero polynomial $P$ the normalized mirror-quintic coefficients
$$P(n)\frac{(5n)!}{(n!)^5\,5^{5n}}$$
cannot be compact finite-order moments, even on any fixed arithmetic progression. This covers all nonzero linear combinations of the Euler derivatives in \cite{mirror}, independently of any hypothesis on period values. The same obstruction applies to positive integral Raney parameters via the rational prefactor, with no restriction on the relative size of the $2$ parameters.

For factorials of linear forms in several variables, the obstruction can be invisible on the coordinate axes.

{\samepage
\begin{theorem}
Take distinct nonzero vectors $a\in\mathbb N_0^r$ in a finite set, integral exponents $e_a$, $u\in(C^\times)^r$, and $R\ne0$ rational regular on $\mathbb N_0^r$. The joint array
$$m_{\mathbf n}=u^{\mathbf n}R(\mathbf n) \prod_a\big((a\cdot\mathbf n)!\big)^{e_a}$$
admits a realization of finite order on some compact product exactly when all $e_a$ vanish and $R$ is polynomial. The least order then equals its total degree. Factors with additional integer shifts $\ge0$ are covered after extracting the corresponding rational factors and collecting equal vectors.
\end{theorem}
\par}

\begin{proof}
Take positive integral $v$ away from the finitely many hyperplanes equating $2$ distinct $a\cdot v$, and with $R(tv)$ not identically zero in $t$. Such vectors are Zariski dense since the positive integral grid is dense by induction and the constraints remove proper algebraic sets. The moments $m_{nv}$ are obtained by pushforward under the monomial $\mathbf X^v$. Lemma~\ref{p:push} and Proposition~\ref{p:ratio} exclude any surviving nonzero exponent.

Suppose now that the order is at most $h$ and no factorials remain. By Theorem~\ref{p:hyper}, $R(nv)$ agrees eventually with a polynomial of degree at most $h$ in $n$, since the limit at infinity of the consecutive-term ratio is $u^v$. This is a rational function identity. Expand $R$ at the origin. Its homogeneous terms of degrees greater than $h$ vanish on a Zariski dense set of $v$, hence vanish identically. Thus $R$ is polynomial of degree at most $h$. Conversely apply $R(X_1\partial_{X_1},\ldots,X_r\partial_{X_r})$ to the test polynomial and evaluate at $u$. This gives the moments with order at most $\deg R$.
\end{proof}

For instance the array $\binom{n+m}{n}$ is identically one on each coordinate axis. Its joint realization is impossible in every finite order. More generally the theorem applies to every nonconstant multinomial factorial quotient whose linear forms do not cancel.

D-finiteness gives a test at a single prime. Without it the problem for arbitrary character laws remains open. The diagram compares the translation and D-finiteness tests.

\begin{center}
\hypersetup{linkcolor=linkred}
\begin{tikzpicture}[every node/.style={font=\small},box/.style={draw,rounded corners=2pt,align=center,text width=.245\linewidth,inner sep=4pt},edge/.style={->,thick}]
\node[box] (a) at (0,0) {Translation cycles\\on small balls};
\node[box] (b) at (0,-1.65) {Support on\\root cosets};
\node[box] (c) at (4.85,0) {Mahler expansion\\on $\mathbf Z_p$};
\node[box] (d) at (4.85,-1.65) {\hyperref[p:poissonthreshold]{Poisson threshold}};
\node[box] (e) at (0,-3.3) {Repeated roots\\and weights};
\node[box] (f) at (4.85,-3.3) {\hyperref[p:separated]{Dimension formula}};
\node[box] (g) at (9.7,0) {Polynomial cutoffs\\and finite jets};
\node[box] (h) at (9.7,-1.65) {\hyperref[p:finitejets]{D-finite rigidity}};
\node[box] (i) at (9.7,-3.3) {Joint moments\\and factorial ratios};
\draw[edge] (a)--(b); \draw[edge] (b)--(d); \draw[edge] (c)--(d);
\draw[edge] (b)--(e); \draw[edge] (e)--(f); \draw[edge] (d)--(f);
\draw[edge] (g)--(h); \draw[edge] (h)--(i);
\end{tikzpicture}
\end{center}

A translation equation can allow an entire coset in the support. A D-finite ordinary moment series forces the support to be finite once we impose a finite order on the functional.

\section{Free products of bounded measures}

Can bounded $p$-adic measures of mass $1$ be realized as laws of free variables? This problem from~\cite{OB} asks for a joint functional. Requiring an observable to have a compactly supported scalar law is a stronger condition. We work over $C=\mathbb C_p$ without positivity assumptions.

Let $A$ be a unital $C$-algebra with a unital linear form $E:A\to C$, called the expectation. The law of $X\in A$ is the linear form $\mu:C[x]\to C$ given by $\mu(f)=E(f(X))$. Thus $m_n=E(X^n)$. Unital subalgebras are free if the expectation of a product of centered entries from successively different subalgebras vanishes. Here $X$ is centered when $E(X)=0$. Subfamilies on disjoint sets of indices generate free subalgebras, since centered elements in each generated algebra are sums of nonempty alternating centered words. These algebraic conventions are those of free probability \cite{NS}.

For free $X,Y$ of laws $\mu,\nu$, the laws of $X+Y$ and $XY$ are denoted by $\mu\boxplus\nu$ and $\mu\boxtimes\nu$.

{\samepage
\begin{theorem}\label{p:banach}
Given mass-one bounded measures $\mu_i$ on nonempty compact sets $E_i\subset C$, the algebraic unital free product of the $C(E_i,C)$ admits a submultiplicative non-Archimedean norm whose completion carries the free product expectation of norm $1$. The canonical embeddings satisfy
$$\|\iota_i(f)\|=\max\left(\|f\|_\infty,\|\mu_i\|\sup_{x,y\in E_i}|f(x)-f(y)|\right)$$
In particular $\|\iota_i\|=\|\mu_i\|$, the smallest possible norm with contractive expectation.
\end{theorem}
\par}

\begin{proof}
Take the algebraic unital free product. Each vector space of functions splits into constants and the kernel of $\mu_i$. Hence the free product has the vector space decomposition into constants and alternating tensor products of those kernels. Indeed each word reduces by multiplying adjacent letters from the same algebra and splitting off constants. For independence of these reduced words, act by left multiplication on their formal direct sum. For each $i$ that sum is the tensor product of the $i$th algebra with the space of reduced words not starting in $i$, including the empty word. The action on the first factor implements the reductions, and applying a reduced word to the empty word recovers its tensor. Projection on the constant summand is the required unique algebraic expectation.

For a word $w=f_1\ldots f_k$ with $f_j\in C(E_{i_j},C)$ put
$$c(w)=\prod_{j=1}^k\|\mu_{i_j}\|\|f_j\|_\infty,\qquad \|a\|=\inf_{a=\sum_w\lambda_w w}\max_w|\lambda_w|c(w)$$
Here $c(1)=1$ for the empty word. Concatenation gives submultiplicativity of this ultrametric seminorm. We claim that $|E(w)|\le c(w)$. Merging consecutive letters of the same index cannot increase $c(w)$, since $\|\mu_i\|\ge1$. For a nonempty alternating word, freeness gives
$$E\left(\prod_{j=1}^k(f_j-\mu_{i_j}(f_j))\right)=0$$
In the expansion every term other than $E(w)$ omits at least one letter. Each scalar replacing a letter has absolute value at most $\|\mu_{i_j}\|\|f_j\|_\infty$. Induction now gives the claim, hence $|E(a)|\le\|a\|$.

To see that the seminorm separates points of the whole free product, choose $e_i\in E_i$ and decompose again into reduced words, this time using the ideals
$$I_i=\{f\in C(E_i,C)\mid f(e_i)=0\}$$
For each alternating index list $i_1,\ldots,i_k$ the component in $I_{i_1}\otimes\ldots\otimes I_{i_k}$ is a function of $k$ separate variables. This representation is injective. Indeed in each factor we need only a finite-dimensional subspace for any given tensor, and the point evaluations span its dual since they separate its elements.

Give such a component the supremum norm of this function multiplied by $\prod_j\|\mu_{i_j}\|$. Take the maximum $N$ over all components, with the ordinary absolute value on scalars. This is a norm. To multiply $2$ components, concatenate their variables if the adjacent indices differ. If they agree, restrict the corresponding pair of variables to the diagonal. The product still vanishes at the chosen point in this variable and one factor $\|\mu_i\|\ge1$ disappears. Hence $N$ is submultiplicative.

For a single letter we have
$$N(f)=\max\left(|f(e_i)|,\|\mu_i\|\cdot\|f-f(e_i)\|_\infty\right)\le\|\mu_i\|\cdot\|f\|_\infty$$
Consequently $N(a)\le\|a\|$ by the infimum formula, so $\|\,\cdot\,\|$ is a norm. For $f$ the reverse bound follows by writing $f=f(e_i)+(f-f(e_i))$. The ultrametric inequality identifies $\|f-f(e_i)\|_\infty$ with the oscillation in the statement, proving the formula. The expectation extends to the completion and has norm $1$ by unitality. Finally $\mu_i=E\iota_i$ forces $\|\mu_i\|\le\|\iota_i\|$ in every such realization.
\end{proof}

The coordinate functions $x\to x$ have the prescribed laws. Which polynomials in them have laws given by bounded measures on compact subsets of $C$? Take $2$ copies of the symmetric Bernoulli law $\beta=\frac12(\delta_{-1}+\delta_1)$, of norm $2$ at $p=2$.

{\samepage
\begin{example}
Let $X,Y$ be the corresponding $2$ free coordinate functions. Then $X^2=Y^2=1$ and both means vanish. By freeness an alternating word of positive length has expectation zero. Thus in expanding $(X+Y)^n$ we count exactly the words reducing to the identity under $X^2=Y^2=1$. The Cayley graph of the free product of $2$ groups of order $2$ is a line, so the moments are
$$E((X+Y)^{2k})=\binom{2k}{k},\qquad E((X+Y)^{2k+1})=0$$
The series $(1-4z^2)^{-1/2}$ is algebraic and has no rational expression, since $1-4z^2$ has simple roots. It is D-finite by differentiation, hence Theorem~\ref{p:finitejets} excludes a compact realization of any finite order. On the other hand each positive power of $XY$ is alternating and centered. Thus $\beta\boxtimes\beta=\delta_0$, whereas $\beta\boxplus\beta$ fails the finite-order test. The program \texttt{probability3.py} carries out these word reductions through order $40$.
\end{example}
\par}

This example leaves open whether the additive obstruction depends on the $2$ atoms or the zero means.

\section{Free sums and powers}

For free variables $X,Y$ of laws $\mu,\nu$, the free additive convolution $\mu\boxplus\nu$ is the law of $X+Y$. To compute it we use the moment series and the Cauchy transform
$$M_X(z)=\sum_{n\ge0}E(X^n)z^n,\qquad G_X(x)=x^{-1}M_X(x^{-1})$$
Write $K_X(w)=w^{-1}+O(1)$ for the inverse branch of $G_X$ at infinity, so $G_X(K_X(w))=w$. The additivity of the $R$-transform $R_X(w)=K_X(w)-1/w$ reads
$$K_{X+Y}=K_X+K_Y-\frac1w$$
Here is a formal verification. In Laurent series put $a=(K_X-X)^{-1}$ and $b=(K_Y-Y)^{-1}$, both with expectation $w$. Then
$$a\left(K_X+K_Y-\frac1w-X-Y\right)b=w-\frac{(a-w)(b-w)}{w}$$
The centered factors are $O(w^2)$. Invert the right side geometrically, multiply on the left by $b$ and on the right by $a$, and take expectation. All positive powers of the centered product have zero contribution by freeness, even with the outer factors expanded into centered and scalar parts. The result is $E(ba)/w=w$, proving the additive identity.

For algebraic moment series, compact realization of some finite order is equivalent to rationality. Indeed algebraic series are D-finite by differentiation inside a finite function field extension. Theorem~\ref{p:finitejets} gives necessity. Conversely partial fractions of $G_X$ give a finite list of derivative evaluations because $G_X$ vanishes at infinity. A bounded measure exists exactly when its poles are simple. Degree hereafter means the degree of a rational map of projective lines, independent of the displayed presentation.

{\samepage
\begin{theorem}\label{p:add}
Suppose $X_1,\ldots,X_r$ are free and all their $G_i=G_{X_i}$ are rational, of finite degree. The law of $\sum X_i$ has a compact realization of finite order if and only if at most $1$ law is not a point mass. If its Cauchy transform is rational of degree $d$, then
$$1-\frac1d=\sum_{i=1}^r\left(1-\frac1{d_i}\right)$$
where $d_i$ is the degree of $G_i$.
\end{theorem}
\par}

\begin{proof}
All the $K_i$ are algebraic. The additive identity makes $K_{\sum X_i}$ algebraic, and the compositional inverse of an algebraic branch is algebraic by exchanging coordinates in its equation. Hence it suffices to test rationality of the output $G$.

For any rational Cauchy transform of degree $e$, its inverse has $e$ conjugate branches over $C(w)$, since $[C(x):C(G(x))]=e$ and the extension is separable. Exactly one branch has a pole above $w=0$, with principal part $1/w$. Indeed at $x=\infty$ the map is $1/x+O(x^{-2})$, giving one unramified preimage, and all other preimages are finite. Thus the normalized field trace of the inverse has coefficient $1/e$ at $w^{-1}$. Take the normalized trace of the iterated additive identity in a common finite extension. Transitivity gives the displayed equality. $2$ degrees at least $2$ would make its right side at least $1$. A degree-one Cauchy transform is $1/(x-a)$ by normalization, the law $\delta_a$. Each such law translates the sum by $a$ by the additive identity, proving the converse.
\end{proof}

The criterion applies to linear combinations by dropping zero coefficients and dilating the inputs. For probability measures on $\mathbb R$ the finite support obstruction follows from the atom formula of Bercovici and Voiculescu \cite{BV}. Each atom of a free sum comes from a pair of atoms of masses $a,b$ with $a+b>1$ and has mass $a+b-1$. Any $2$ contributing pairs share an atom, since disjoint pairs would have total mass greater than $2$. Thus if $s\ge1$ pairs contribute, they all share one atom, say of mass $a$. When neither law is a point mass their contributions sum to at most $1-s(1-a)<1$. In fact Bercovici and Wang \cite{BW} exclude a gap between atoms in this case. Our proof allows arbitrary scalar weights and derivatives subject to mass $1$.

{\samepage
\begin{corollary}\label{p:freeobs}
For any $2$ compact mass-one bounded measures, all sums of a continuous observable from each of the $2$ free factors have compact finite-order realizations if and only if at least $1$ measure is a point mass. With neither measure a point mass there are $2$ clopen indicators whose sum fails this test. For that pair there is no common compact set, fixed order and uniform bound realizing the sums of their polynomial approximations as the approximation errors tend to zero.
\end{corollary}
\par}

\begin{proof}
If every clopen mass is zero or one, each finite clopen partition has exactly one cell of mass $1$, by characteristic $0$. Refinement and compactness give a single common point in the selected cells, so the law is its point mass. Otherwise take indicators with masses outside $\{0,1\}$ in both factors. Their laws are $2$-point laws, and Theorem~\ref{p:add} excludes the sum. Uniform polynomial approximants exist by Section~\ref{p:poisson}. By Theorem~\ref{p:banach} the moments of their sums converge termwise. A uniform divided-difference estimate on a common compact set would pass to the limit on every polynomial. If one measure is a point mass, any observable on that side translates the other law.
\end{proof}

The same comparison of inverse branches also applies to a single law and its free powers.

{\samepage
\begin{corollary}
For $t\in C-\{0,1\}$ define the free additive power $\mu^{\boxplus t}$ of a law $\mu$ by $K_t=1/w+t(K-1/w)$. If both laws have compact finite-order realizations and either moment series is D-finite, the original law is a point mass.
\end{corollary}
\par}

\begin{proof}
One Cauchy series is rational, so both are algebraic by the formula and inversion. Both are therefore rational. If $K$ has a conjugate finite over $w=0$, the corresponding conjugate of $K_t$ has principal part $(1-t)/w$, which is neither zero nor $1/w$. Thus $K$ has degree $1$. Point masses do yield powers, by scalar multiplication of the atom.
\end{proof}

The same branch calculation also gives an exact finite test for arbitrary scalar weights, with no choice of positivity in $C$. Take rational Cauchy transforms with distinguished inverses $K_i$, a common finite Galois extension of $C(w)$ containing them and its group $\Gamma$. Use the embedding at $w=0$ where the chosen branches have their prescribed expansions. For $t_i\in C$ put
$$K=\frac1w+\sum_i t_i\left(K_i-\frac1w\right),\qquad D(g)=\sum_{i:\,gK_i\ne K_i} t_i\qquad(g\in\Gamma)$$
The inverse of $K$ uniquely specifies a mass-one moment sequence.

{\samepage
\begin{theorem}
This sequence admits a compact finite-order realization if and only if $D(g)=1$ whenever $gK\ne K$. If no nonempty subset of weights sums to zero, this is equivalent to $D(g)=1$ whenever $g$ moves at least one of the $K_i$. In particular if all weights are positive rationals summing to one, realization occurs exactly when the input laws are translates of a single law.
\end{theorem}
\par}

\begin{proof}
Every conjugate $gK$ has principal part $(1-D(g))/w$, since only the distinguished inverse of each input can have a pole there. Rationality of the output gives necessity by the unique pole branch argument in Theorem~\ref{p:add}. Conversely the condition makes every conjugate except $K$ regular at zero, and there are no poles over any other value of $w$, even infinity, since the only pole of the coordinate $x$ on each input line maps to zero under $G_i$. The monic minimal polynomial of $K$ over $C(w)$ therefore has coefficients with at most simple poles at zero and no other poles. Indeed each coefficient is a sum of products of distinct conjugates. Thus
$$P(K)+w^{-1}Q(K)=0,\qquad P,Q\in C[X],\quad P\text{ monic}$$
Since $K$ is nonconstant, $P(K)\ne0$. This gives rationality of $w$ in $K$, hence compact finite-order realization by the same partial-fraction test.

An element fixing $K$ has $D(g)=0$ by its principal part, proving the simplified test. For positive rational weights summing to one, every $g$ must fix either all or none of the $K_i$. Their stabilizers agree, so $C(w,K_i)=C(K_i)$ are all the same by Galois correspondence. $2$ generators of a rational function field differ by a fractional linear transformation by multiplicativity of degrees. The common leading term $1/w$ forces that transformation to be a translation. Conversely translations change the inverse by a constant, yielding another translate under the displayed combination.
\end{proof}

\section{Free products of random variables}

Multiplication behaves differently. For free variables $X,Y$ of laws $\mu,\nu$, the free multiplicative convolution $\mu\boxtimes\nu$ is the law of $XY$. We use ordinary moments, without an involution. Put $P_X=M_X-1$. For $P_X\ne0$ let $u_X(t)$ be an inverse of $P_X$ tending to zero. If $k$ is the order of vanishing at zero, this means a formal series in $t^{1/k}$ of order $1/k$, obtained by extracting a $k$th root of the leading unit and reverting the resulting linear series.

Arizmendi \cite{Ariz} treats the $S$-transform when the first nonzero moment has arbitrary degree, using positivity to choose a branch. We give the formal argument over $\mathbb C_p$, where it suffices to make compatible choices of roots.

{\samepage
\begin{lemma}\label{p:S}
If $P_X\ne0$ and $E(Y)\ne0$, then $P_{XY}\ne0$ and we may take
$$u_{XY}(t)=\frac{1+t}{t}u_X(t)u_Y(t)$$
The statement also holds with the roles of the $2$ orders of vanishing interchanged.
\end{lemma}
\par}

\begin{proof}
With the $S$-transform $S_X(t)=(1+t)u_X(t)/t$ this reads $S_{XY}=S_XS_Y$ \cite{NS,RS}. Set $u=u_X$, $v=u_Y$, $a=(1-uX)^{-1}$, $b=(1-vY)^{-1}$ and $s=1+t$. A direct multiplication gives
$$a\left(1-\frac{suv}{t}XY\right)b=s-\frac{(a-s)(b-s)}{t}$$
The product divided by $t$ has positive order since one of $u,v$ has order $1$ and the other has strictly positive order. Inversion and the centered-word calculation of the additive identity give $M_{XY}(suv/t)=s$. This also proves the assertion when the centered variable has its first nonzero moment in arbitrary degree.
\end{proof}

For a product we must determine when these inverse branches combine to give a rational moment series. Point masses and centered factors require separate treatment.

{\samepage
\begin{theorem}\label{p:multlaw}
Let $X_1,\ldots,X_r$ be free with rational moment series. Consider compact realizations of finite order for the law of $X_1\ldots X_r$.
\begin{enumerate}
\item A zero point mass, or $2$ or more centered variables, gives the law $\delta_0$. Otherwise delete all nonzero point masses, recording their product as a final dilation. With at most $1$ factor left, realization always holds.
\item With $3$ or more factors left, realization is impossible.
\item With $2$ factors left, realization holds exactly in the following cases. Both reduced rational moment series have the form
$$M_i(z)=\frac{1+a_i z}{1+b_i z+c_i z^2},\qquad c_i\ne0$$
Either $a_1=a_2=0$, or both $a_i$ are nonzero, both means $m_i=a_i-b_i$ are nonzero, and the rational identity
$$M_2\left(\frac{m_1 z}{m_2(1+a_1 z)}\right)=M_1(z)$$
holds.
\end{enumerate}
In every positive case a bounded compact measure exists precisely when the output Cauchy transform has only simple poles.
\end{theorem}
\par}

\begin{proof}
For computing moments a deterministic variable may be replaced by its scalar, by uniqueness of the free joint moments. With $2$ centered factors, cut the word between them. Each part has mean zero because the expectation of a product with distinct indices factors into the means. The $2$ parts are free, and every positive power of their product is an alternating centered word. This proves the exceptional zero case.

After deletions assume $r\ge2$. The product moment series is algebraic by Lemma~\ref{p:S} and inversion. At most $1$ mean vanishes, so the lemma iterates, including when a partial product is centered. Write $u_i=u_{X_i}$ and let $U$ be the resulting inverse of the product series minus one. Then
$$U=\left(\frac{1+t}{t}\right)^{r-1}\prod_i u_i$$
Suppose the product moment series is rational. No conjugate of $U$ can vanish at $t=-1$, because the moment series at zero is one. Use the valuation $\operatorname{ord}_{t+1}$ in an algebraic closure of $C((t+1))$, normalized by $\operatorname{ord}_{t+1}(t+1)=1$. For input $i$ of rational map degree $e_i=\deg M_i$, the average order of its inverse over all conjugates is
$$-\frac{\mathbf{1}_{M_i(\infty)=0}}{e_i}$$
Indeed no inverse vanishes there. If infinity lies over zero for $M_i$ with multiplicity $j$, there are $j$ branches with pole order $1/j$, by inversion in the coordinate $1/z$, and the others are units. Using all embeddings of a common finite normal extension averages each set of conjugates uniformly. Consequently
$$r-1\ \le\ \sum_i \frac{\mathbf{1}_{M_i(\infty)=0}}{e_i}\ \le\ \frac r2$$
A degree-one series with value $0$ at infinity would give $1/(1-bz)$ and has been deleted. This proves (2) and forces $2$ degree-$2$ inputs with zero value at infinity in (3).

In the equality case every conjugate of $U$ has order $0$ at $-1$. A zero numerator coefficient $a_i=0$ gives inverse order $-1/2$ everywhere. A nonzero $a_i$ gives orders $-1$ and $0$. Thus either both coefficients vanish or both are nonzero. In the latter case the poles must occur on complementary branches. The fields $C(t,u_i)$ are quadratic and must coincide. Otherwise their compositum would allow independent conjugations, permitting $2$ simultaneous poles. Since $t=P_i(u_i)$, equality of fields means that $u_2$ is a fractional linear function of $u_1$. Both vanish at the chosen place over $t=0$, so their orders there agree. As at most $1$ factor was centered, both means are nonzero. The fractional linear function fixes zero and sends the other point $-1/a_1$ above $t=-1$ to infinity. Its derivative at zero is $m_1/m_2$. This gives exactly the stated identity.

Conversely put $s=t/(1+t)$. If the fractional linear identity holds, the inverse germs satisfy
$$u_2=\frac{m_1u_1}{m_2(1+a_1u_1)},\qquad s=\frac{u_1(m_1-c_1u_1)}{1+a_1u_1}$$
Thus $U=u_1u_2/s$ is a fractional linear function of $u_1$, given by
$$U=\frac{m_1u_1}{m_2(m_1-c_1u_1)}$$
Consequently $u_1$ and $t=M_1(u_1)-1$ are rational in $U$.

When $a_1=a_2=0$, write $u=u_1,v=u_2$. The equations $s=-b_1u-c_1u^2=-b_2v-c_2v^2$ and $U=uv/s$ imply
$$v=U(-b_1-c_1u),\qquad u=U(-b_2-c_2v)$$
This linear system has determinant $1-c_1c_2U^2$ and expresses $u,v$, hence $t$, rationally in $U$. The partial-fraction test completes the proof.
\end{proof}

The quadratic exceptions include a familiar recurrence with integral coefficients.

{\samepage
\begin{example}
Take $2$ free copies of the law $\mu$ with $M(z)=1/(1-z-z^2)$. By the linear system the moment series of $\mu\boxtimes\mu$ is $(1-z)^2/(1-3z+z^2)$. Both input and output have Cauchy transforms with only simple poles over $C$ for every prime. Thus $\mu$ and $\mu\boxtimes\mu$ are bounded measures on compact sets, while $\mu\boxplus\mu$ fails the test at every finite order. The weights need not be positive real numbers.
\end{example}
\par}

The $2$ exceptional families in Theorem~\ref{p:multlaw} and the Fibonacci example are checked through order $40$ in \texttt{probability3.py} by expanding words in the $2$ free variables.

There is a direct combinatorial check. For a law $\mu$ with free cumulants $\kappa_n(\mu)$ put $\kappa_\pi(\mu)=\prod_{B\in\pi}\kappa_{\#B}(\mu)$. The product formula of Nica and Speicher~\cite{NS} reads
$$\kappa_n(\mu\boxtimes\nu)=\sum_{\pi\in NC(n)}\kappa_\pi(\mu)\kappa_{K(\pi)}(\nu)$$
Here $K(\pi)$ is the Kreweras complement, the largest partition of the interlaced positions whose union with $\pi$ is noncrossing. The program \texttt{kreweras.py} recovers the first moments $1,1,3,8,21,55,144,377,987,2584$ of the Fibonacci product from this formula.

\section{Quantum permutation characters}
Let $A$ be a finite \'etale algebra of rank $N\ge4$ over a field $F$ of characteristic $0$. Its quantum automorphism group $G=G^+(A)$ preserves $tr(a)=Tr(L_a)/N$, where $L_a(x)=ax$. The algebras $B=F(G)$ are precisely the Hopf forms of $F(S_N^+)$ \cite{series2,GL}. After splitting $A$, the coaction $\alpha:A\to A\otimes B$ is the usual coaction of $S_N^+$ on $N$ points.

Let $h$ be the normalized Haar functional on $B$. After splitting, the main character is $\chi=\sum_i u_{ii}$ and the fusion rule gives the simple characters as $P_j(\chi)$ for the monic polynomials
$$P_0=1,\qquad P_1(t)=t-1,\qquad P_{j+1}(t)=(t-2)P_j(t)-P_{j-1}(t)\quad(j\ge1)$$
see \cite{banica,series2}. The law $L$ of $\chi$ is $\pi_1$, with $L(t^j)=h(\chi^j)=\#NC(j)=C_j$. Its Hankel determinants satisfy
$$\det(L(t^{i+j}))_{0\le i,j\le d}=1\qquad (d\ge0)$$
Indeed, multiplication by $t$ in the basis $P_j$ has symmetric tridiagonal matrix $J$ with off-diagonal entries one and diagonal $1,2,2,\ldots$. The Haar functional extracts the coefficient of $P_0$. Hence $L(t^j)=(J^j)_{00}$, and the Hankel matrix is the Gram matrix of $e_0,Je_0,\ldots,J^d e_0$, unit triangular in the coordinate basis. Both statements are unchanged by extension of scalars.

{\samepage
\begin{proposition}
Let $A$ be a finite \'etale algebra of rank $N\ge4$ over a field $F$ of characteristic $0$. Put $G=G^+(A)$ and $B=F(G)$. Let $h$ be the normalized Haar functional on $B$ and $\chi_V$ the character of a finite dimensional comodule $V$. For every nonconstant $P\in\mathbb Q[t]$ the moments
$$m_n=h(P(\chi_V)^n)$$
are rational. For any prime $p$ they admit a realization of finite divided-difference order on some compact subset of $\mathbb C_p$ if and only if $V$ becomes a sum of trivial comodules over an algebraic closure.
\end{proposition}
\par}

\begin{proof}

After splitting $A$ we may compute in the coordinate Hopf algebra $\mathbb C(S_N^+)$. Indeed, the finitely many coefficients specifying $V$ in this model belong to the split algebra over a finitely generated subfield of characteristic $0$, which embeds into $\mathbb C$. The coaction identities descend to that subfield, as does triviality of a coaction if it holds after extension. Haar evaluation commutes with extension by uniqueness of the normalized integral. Equivalently, on a character it is the trace of the projection onto invariants.

By the fusion rule just recalled, $\chi_V=Q(\chi)$ with $Q=\sum_j b_j P_j$ and $b_j$ is the multiplicity in $\{0,1,\ldots\}$ of the $j$th simple. If only the trivial comodule occurs the moments come from the point mass at $P(\dim V)$. Otherwise the highest degree with $b_j>0$ is positive and cannot cancel. Put $R=P\circ Q$, a nonconstant rational polynomial.

We have $L(f)=h(f(\chi))$ on $\mathbb Q[t]$, with the Catalan moments computed above. In particular $m_n=L(R^n)\in\mathbb Q$, so these values are the same over the original field. To see that their series is algebraic, let $M(w)=\sum_{k\ge0}L(t^k)w^k$, so $M=1+wM^2$. Over a splitting field of $1-zR(t)$ take partial fractions
$$\frac{1}{1-zR(t)} =\sum_{i=1}^{\deg R}\frac{a_i(z)}{1-t/\rho_i(z)}$$
The roots $\rho_i$ are distinct since a common root with $R'$ would make $1/z$ algebraic over $\mathbb Q$. For any extension of the $z$-adic valuation they have negative valuation by $R(\rho_i)=1/z$. Expansion in $t/\rho_i$ therefore converges coefficientwise in the completion, with only finitely many powers of $t$ contributing up to each valuation bound. Applying $L$ term by term gives
$$\sum_{n\ge0}m_nz^n=\sum_i a_i(z)M(1/\rho_i(z))$$
Each term is algebraic over $\mathbb Q(z)$. The series is consequently D-finite, also over $\mathbb C_p$.

Since the leading Hankel determinants of $L$ are all one, Sylvester's criterion makes $L(f^2)>0$ for every nonzero real polynomial $f$, after scalar extension to $\mathbb R$. The polynomials $1,R,\ldots,R^d$ have distinct degrees. Their Gram matrix $(m_{i+j})_{0\le i,j\le d}$ is therefore positive definite for every $d$. Its nonzero rational determinant remains nonzero over $\mathbb C_p$. 
If the moment series were rational, its coefficients would satisfy a linear recurrence from some index on. The Hankel matrices would then have bounded rank, a contradiction. By Theorem~\ref{p:finitejets} this rules out every finite-order realization.
\end{proof}

For the main character $\chi$ this recovers the obstruction for $\pi_1$. The argument applies even to a polynomial in a reducible character. A different question concerns the possible free sums outside the D-finite case. Corollary~\ref{p:freeobs} provides a test with clopen observables, while the classification for the coordinate functions of $2$ arbitrary bounded measures is still open.

\setlength{\parskip}{0pt}

\section{Computational checks}

\begingroup
\setlength{\parskip}{3pt plus 1.7pt minus .5pt}

The programs and reference outputs are available on the authors' GitHub pages (\href{https://github.com/teobanica}{teobanica} and \href{https://github.com/sapinedamo}{sapinedamo}). From the directory \texttt{code6-3-22}, run \texttt{python3 check.py} with Python 3.10 or later and assertions enabled. The program uses only the standard library and compares each output with its reference file, ignoring whitespace. The file \texttt{checks.txt} lists the expected output of the comparison. The file \texttt{README.md} lists the programs and their reference files.

For Proposition~\ref{p:repeated}, \texttt{padic\_check.py} computes the normalized weights on the first $p^k$ integers for $1\le k\le5$ and $p=2,3,5,7$. The $110$ tests check the total mass, the digit valuations, the translation recurrence and the defect at the last atom. At $m=1$ the program also checks the falling factorial moments. The calculations use residues modulo $p^{12}$ and record valuations up to $12$.

For Theorem~\ref{p:grid}, \texttt{padic2\_check.py} iterates the weighted translation on point masses with a monic quadratic weight. The $324$ comparisons cover grid lengths $1$ through $9$. The program also checks the backward difference primitives in the proof of Theorem~\ref{p:jetpoisson} at $396$ arguments. For Lemma~\ref{p:push}, it computes mixed divided differences of the resolvent of $xy+2y^2-x^3$ by interpolation and by the product rule. The $2$ rational values agree in all $45$ cases.

For Lemma~\ref{p:digitcost} and Theorems~\ref{p:digitgraph} and \ref{p:strip}, \texttt{rootdigits.py} compares direct products and digit counts, then compares the graph criterion with the partial sums of one digit period, including its net change of height. For $p=2,3,5,7$ it tests $299$ reduced gaps $a$ with $0<a<1$, denominator at most $17$ prime to $p$, counting each prime separately. The $2$ criteria agree in every case, giving full dimension in $31$. For triples $0,i/m,j/m$ with $0<i<j<m$, using $m=7$ except $m=5$ at $p=7$, the graph gives full dimension in $6$ of $51$ cases. All $4$ complete grids pass. Direct valuations agree with the digit costs for all $24032$ products in these pairs and triples through index $32$.

For Lemma~\ref{p:transport} the same program compares the power and falling factorial recursions for $P=x(x-a)$ at $a=1/3,-1/4,0,2$ and $t=5,-3/5$ over $\mathbb Q$. Through total degree $6$ the composition identity holds on all $56$ test lines $y=rz$ with $0\le r\le6$, which determine the homogeneous terms to this order. In each test we truncate $U$ at $6$, so the difference on a line has degree at most $18$. Evaluating at $0,\ldots,18$ and taking finite differences after division by $z^7$ checks the required vanishing.

For Theorems~\ref{p:segment} and \ref{p:periodic}, \texttt{segments.py} checks $21401$ valuation and residue pairs, $114$ maximum recursions and $88$ multilevel comparisons with direct projection at $p=2,3,5$. The $10$ tests include repeated roots. At $5$ the unfiltered products from level $5$ to levels $1$ through $4$ have ranks $1$ and $2$ for the respective gaps $1/4$ and $1/3$, at both unit residues tested. These are finite comparisons. Termination follows from the proof.

For Proposition~\ref{p:unitexample}, \texttt{units.py} strips the factors of $3$ from each denominator for levels $k=3,\ldots,9$. It checks the $3$-step products with bottom rows $(1,2)$ and $(1,0)$ and the repetitions in this range.

Independently, \texttt{minors.py} computes the $2$ sizes of Theorem~\ref{p:minor} from the falling factorial recurrence. For $p=5$ it takes $t=\pm\sqrt5$ and gaps $\pm1/3,\pm1/4,1/2,1$ through $N=5^4$. For $p=3$ it takes $t=\pm3$ and gaps $-1/13,1/2$ through $N=3^9$. After multiplying the rows by $p^{10}$ it keeps them modulo $p^{21}$ and checks integrality. The initial identity rows bound the minimum valuations of entries and determinants by $10$ and $20$, respectively, so this precision determines both maxima exactly.

For the free variables of Theorem~\ref{p:banach}, \texttt{probability3.py} reduces alternating words in centered variables over the integers. It checks the sum and product of $2$ symmetric signs and the Fibonacci example through order $40$. For the $2$ exceptional families of Theorem~\ref{p:multlaw} it compares the moments through the same order on $36$ and $25$ parameter pairs, respectively.

The program \texttt{kreweras.py} enumerates the $6917$ noncrossing partitions in degrees $1$ through $9$. It checks the signs, the Fibonacci product and the same $36$ and $25$ pairs by free cumulants. It also checks a pair with means $-2$ and $7$ and computes shifted Hankel determinants through size $4$ for $2$ further pairs.

The finite identities illustrate the translation and moment formulas. The support and convergence assertions use the analytic arguments in the text.

\endgroup

\medskip
\noindent
\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}